\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The prime factors of binary quadratic forms on short families of lines},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathrm N}

\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}

\newcommand{\EE}{\mathbb E}

\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}

\newcommand{\cE}{\mathcal E}

\newcommand{\cJ}{\mathcal J}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\e}{\mathrm e}
\newcommand{\vp}{\varphi}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\rf}{\mathfrak f}

\newcommand{\rh}{\mathfrak h}
\newcommand{\rs}{\mathfrak s}
\newcommand{\rn}{\mathfrak n}
\newcommand{\rB}{\mathfrak B}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\cX}{\mathcal X}
\newcommand{\rk}{\mathbf r}
\newcommand{\bV}{\mathbf V}
\newcommand{\bv}{\mathbf v}
\newcommand{\bP}{\mathbf P}
\newcommand{\FF}{\mathcal F}
\newcommand{\mainH}{\mathrm{H}}

\newcommand{\sort}{\operatorname{sort}}
\newcommand{\stripH}{\mathrm{G}}
\newcommand{\Rep}{\mathop{\rm Re}}
\newcommand{\Imp}{\mathop{\rm Im}}
\newcommand{\ttau}{\tau_F}
\newcommand{\sA}{\mathsf A}
\newcommand{\sB}{\mathsf B}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\newcommand{\Tr}{\operatorname{Tr}}

\begin{document}
\begin{center}
{\LARGE\bfseries The prime factors of binary quadratic forms\\[3pt]
on short families of lines\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $Q(n,m)$ be a fixed integral irreducible binary quadratic form
with positive leading coefficient. For almost all $1\le m\le H$,
we give a joint law for the prime factors of $Q(n,m)$ as $n$ runs
from $N$ to $2N$, where $N^{1/3-o(1)}\le H\le N/C_Q$.
The law keeps both exact prime counts, with and without multiplicity,
the identity and multiplicity of every repeated prime,
the valuations up to any fixed power of $\log N$,
and the ranked logarithms of all prime factors.
The last list has the Poisson--Dirichlet limit of parameter one,
independently of the discrete observations. In particular
the Liouville and M\"obius functions have mean tending to zero
on almost every line, also with a smoothness restriction.

We give a second proof under the Riemann hypothesis for Hecke
characters of the quadratic field. It reaches $H=(\log N)^{0.614}$
with a smaller range of local observations. For the two signs,
outside a set of $m$ with convergent reciprocal sum, this gives
cancellation simultaneously for $C_Qm\le N\le\exp(m^{0.38259})$.
The corresponding unconditional range reaches $m^3$.
For the sum over a single Gaussian rectangle we obtain a
conditional result at height $(\log N)^{0.15343}$ using only
the angular characters of conductor one. The sector version
under this last hypothesis answers a question of Burgin
and Giannitsi on ergodic averages along the number of Gaussian
prime factors.

Both proofs compare the lines with a measure on ideals.
Marking one prime factor by its logarithm reduces the computation
of that measure to a product of local probabilities with one
constraint on its total size.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.08em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\section{How much of a factorization can one see on a line?}\label{sec:results}
Fix $m$, and put $k=n^2+5m^2$. Among $N<n\le 2N$, how often
does $k$ have both an even number of prime factors, counted with
multiplicity, and no prime factor exceeding $\sqrt k$?
We obtain the proportion
\begin{equation}\label{eq:first}
                           \frac{1-\log 2}{2}+o(1)
\end{equation}
on almost every line $1\le m\le N^{1/3}$.
One can also keep the same $m$ while varying $N$ over a long
interval. The question for $m=1$ as $N$ tends to infinity
remains open, even if we drop the condition on the largest prime.

We take a single form
\begin{equation}\label{eq:form}
        Q(n,m)=an^2+bnm+cm^2,\qquad
           a,b,c\in\Z,\quad a>0,\quad \Delta=b^2-4ac
                           \ \text{not a square}.
\end{equation}
Both signs of $\Delta$ are allowed. There is no primitivity
condition. Throughout the paper $N$ is large and $1\le H\le N/C_Q$,
where $C_Q$ is sufficiently large in terms of the form. In particular
$Q(n,m)\asymp_Q N^2$ and is positive in the stated ranges.
All logarithms are natural. Put
\[
           X=C_0 N^2,\qquad L=\log X,\qquad \ell=\log L,
\]
with a sufficiently large constant $C_0$ depending only on $Q$.

\subsect{The discrete observations}
For a positive integer $k$ write $\omega(k)$ for the number of
distinct prime divisors and $\Omega(k)$ for the count with
multiplicity. At a cutoff $y$ put
\[
            \bv(k)=(v_p(k))_{p\le y},\qquad
       D(k)=k/\rad(k),\qquad \rad(k)=\prod_{p\mid k}p.
\]
The integer $D(k)$ specifies every prime occurring at least
twice and its full multiplicity, even above $y$.
Take mutually independent Haar uniform $U_p\in\Z_p$, one for
each prime, and set
\begin{equation}\label{eq:locals}
 V_{p,m}=v_p(Q(U_p,m)),\qquad \bV_m=(V_{p,m})_{p\le y},\qquad
 D_m^*=\prod_p p^{(V_{p,m}-1)_+} .
\end{equation}
Here $t_+=\max(t,0)$. For fixed $m$, outside the primes of
$2a\Delta m$ the probability of a square factor at $p$ is at
most $2/p^2$ by simple lifting. Thus $D_m^*$ is finite almost surely.
Write $E_m=\Omega(D_m^*)$.
Take $\Pi$ independent of these variables with law $\Pois(\ell)$.

For example, consider $n^2+5m^2$ at $p=11$. The nonzero squares
modulo $11$ are $1,3,4,5,9$. Thus $-5$ is a nonsquare.
If $11\nmid m$ then $V_{11,m}=0$. If $11\mid m$, already the
event $11\mid U_{11}$, of probability $1/11$, forces
$V_{11,m}\ge2$. The same event contributes to the difference of
the two prime counts and to the list of valuations.
The model keeps this dependence.

\subsect{The ranked list}
Let $p_1(k)\ge p_2(k)\ge\cdots$ be the prime factors with
multiplicities, followed by ones. Put
\[
             \rk(k)=\big(\log p_i(k)/\log k\big)_{i\ge1}
                    \quad(k>1),\qquad \rk(1)=0 .
\]
The comparison list $\bP$, independent of the preceding variables,
has law $\PD(1)$. This means the decreasing rearrangement of
\begin{equation}\label{eq:gem}
               1-U_1',\quad U_1'(1-U_2'),\quad
                      U_1'U_2'(1-U_3'),\quad\ldots ,
\end{equation}
where the $U_i'$ are independent and uniform on $[0,1]$.
Its entries sum to one almost surely. We use the notation
\begin{equation}\label{eq:obs}
 \begin{split}
   \cA(k)&=(\omega(k),\Omega(k),\bv(k),D(k),\rk(k)),\\
   \cB_m&=(\Pi,\Pi+E_m,\bV_m,D_m^*,\bP).
 \end{split}
\end{equation}
In particular $\Pi$ is independent even of the small valuations.
The spread of the count supplied by a separate range of primes
will justify this approximation.

\subsect{The distance on one line}
Let $\FF_y$ consist of the real functions of these five arguments
bounded in modulus by one and $1$-Lipschitz in the last argument
for the $\ell^1$ norm at each fixed choice of the other arguments.
We allow all decreasing summable lists of nonnegative numbers.
There is no regularity condition in the discrete variables.
For tests ignoring the last list this gives the sum of absolute
differences of the masses, without a factor $1/2$. Define
\begin{equation}\label{eq:error}
 \cE_m(N,y)=
 \frac1N\sup_{I\subset[N,2N]}\ \sup_{f\in\FF_y}
 \abs{\sum_{n\in I} f(\cA(Q(n,m)))-|I|\,\EE f(\cB_m)} .
\end{equation}
Here and below $I$ is a real interval of length $|I|$, with
either convention on the endpoints. Both choices in the two
suprema can be made separately on every line.

\begin{thm}\label{th:forms}
Fix $B,D,\eps>0$ and take $y=L^B$. There is a
constant $c_Q>0$ depending only on the form such that, for
$\delta=c_Q\min(1,\eps)$,
\begin{equation}\label{eq:forms}
 \#\{m\le H:\cE_m(N,y)>\eps\}\ll_{Q,B,D,\eps} H L^{-D}
          \qquad(N^{1/3-\delta}\le H\le N/C_Q).
\end{equation}
The integers $m$ here and in the sequel are positive.
The constants can be ineffective.
\end{thm}

In particular we have convergence in density for
$H\ge N^{1/3-o(1)}$. The choice of $\delta$ in the theorem
depends on the accuracy. We give a second theorem for much
shorter families. Put
\[
       F=\Q(\sqrt\Delta),\qquad
        \alpha=\frac{1-\log 2}{2}=0.1534264\ldots .
\]
Write $(\mainH_F)$ for the Riemann hypothesis for the nonprincipal
Hecke characters of $F$ of angular type with arbitrary finite part,
including type zero. In Section~\ref{sec:field} we specify the
characters and the normalization.

\begin{thm}\label{th:thin}
Assume $(\mainH_F)$. Fix $B,\eps>0$ and take
$y=\exp(B\sqrt\ell)$. For the full range $1\le H\le N/C_Q$,
\begin{equation}\label{eq:thin}
 \#\{m\le H:\cE_m(N,y)>\eps\}
 \ll_{Q,B,\eps} \sqrt H\,(\log(2H))^{1/4}
                       L^{2\alpha}\exp(C_{Q,B,\eps}\sqrt\ell).
\end{equation}
\end{thm}

This is $o(H)$, for example, when $H\ge L^{4\alpha+\eta}$
with any fixed $\eta>0$. We also record a different consequence
of the angular argument. Let $(\stripH)$ be the Riemann hypothesis
for just the characters of $\Z[i]$ given on ideals by
\[
      (z)\longmapsto\exp(4ik\arg z),\qquad 0\ne k\in\Z.
\]
Use the definitions above for $Q(n,m)=n^2+m^2$, replacing $m$
in \eqref{eq:locals} by a second, independent uniform
$p$-adic variable at each prime. Denote the resulting random
observation by $\cB_{\rm box}$.

\begin{thm}\label{th:box}
Assume $(\stripH)$. Let $B,\eta>0$ be fixed, $y=\exp(B\sqrt\ell)$,
and $L^{\alpha+\eta}\le H\le N$. Then
\begin{equation}\label{eq:box}
 \sup_{I,J,f}\frac1{NH}
    \abs{\sum_{n\in I,\,m\in J} f(\cA(n^2+m^2))
                -|I||J|\EE f(\cB_{\rm box})}=o(1),
\end{equation}
where $I\subset[N,2N]$, $J\subset[0,H]$ are intervals and $f\in\FF_y$.
\end{thm}

The modulus in \eqref{eq:box} is taken after summing the lines.
The hypothesis $(\stripH)$ follows from the asserted symmetric
power result of OpenAI \cite[Theorem 1.3]{OAI386} by complex
multiplication. We give the implication and its scope in
Section~\ref{sec:rectangle}. We keep the hypothesis explicit
and do not use that manuscript for $(\mainH_F)$.
In Section~\ref{sec:sectors} we keep the individual prime
ideals over small and repeated primes. We also obtain the
joint law in moving Gaussian sectors, where the count of
Gaussian factors can have different parity from that of the norm.

\subsect{Keeping the polynomial fixed over a range of lengths}

\begin{cor}\label{cor:max}
Let $B>0$ be fixed and let $g(m)>0$ be any given function
with $\log g(m)/\log m\to3$. Outside a set of $m$ with convergent
sum of reciprocals, as $m\to\infty$ we have
\begin{equation}\label{eq:all}
             \sup_{C_Qm\le N\le g(m)}
                          \cE_m(N,L^B)\longrightarrow0 .
\end{equation}
Under $(\mainH_F)$ there is such an exceptional set outside
which, for every fixed $0<\theta<1/(4-2\log 2)$,
\begin{equation}\label{eq:allthin}
      \sup_{C_Qm\le N\le\exp(m^\theta)}
                 \cE_m(N,\exp(B\sqrt\ell))\longrightarrow0 .
\end{equation}
Here $C_Q$ can be enlarged by a fixed factor.
\end{cor}

\begin{proof}
For $M<m\le 2M$ use $H=2M$ and dyadic scales $N_0$ meeting
the required range. We may enlarge $C_Q$ by a factor four
to meet the upper bound on $H$ at each scale. A given
$I\subset[N,2N]$ splits into at most two pieces on two
successive scales. Use $2B$ in the bounds on these scales
and project the larger valuation lists to the required primes.
The other local variables have unchanged laws.
The mean of the Poisson variable changes by $O(1/\log N)$.
Adding an independent Poisson variable of the difference of
the means couples the smaller to the larger with this error
in probability. Choosing a sufficiently small fixed multiple
of the desired accuracy on each piece therefore suffices.

In \eqref{eq:all} there are $O(\log M)$ scales, each with
$N_0\le M^{3+o(1)}$. Thus for any fixed accuracy we can apply
Theorem~\ref{th:forms} with $D=4$ and its corresponding $\delta$.
The sum of reciprocals of the exceptions in the block is
$O((\log M)^{-3})$. In \eqref{eq:allthin} there are $O(M^\theta)$
scales with $\log N_0\ll M^\theta$. By Theorem~\ref{th:thin}
the number of exceptions is at most
\[
                        M^{1/2+(1+2\alpha)\theta+o(1)} .
\]
This exponent stays below one. Sum first over dyadic $M$.
Use a sequence of accuracies decreasing to zero and, in the
second case, exponents increasing to the stated endpoint.
From the $j$th exceptional set keep just a tail with reciprocal
sum less than $2^{-j}$. Their union suffices.
\end{proof}

\subsect{Parity and the example}
The two signs are
\[
        \lambda(k)=(-1)^{\Omega(k)},\qquad
        \mu(k)=(-1)^{\Omega(k)}\ind_{\omega(k)=\Omega(k)} .
\]
Their model expectations are at most
$\abs{\EE(-1)^\Pi}=e^{-2\ell}$ in modulus, also after
multiplication by any function of $(\bV_m,D_m^*)$ bounded by one.
One may impose fixed thresholds on any fixed finite number
of ranked entries at the same time. Indeed, each fragment
in \eqref{eq:gem} has a continuous distribution and there are
almost surely no ties. Approximate the threshold indicators
from both sides by functions with fixed Lipschitz constants,
use the positive estimate on the intervening bands, then shrink
these bands. The normalization is always by $N$ on a line.
The same reasoning applies to \eqref{eq:box} with normalization $NH$.

For \eqref{eq:first}, at most one fragment exceeds $1/2$.
Writing $u$ for the mass left before a break, the conditional
probability of such a fragment is $(1-1/(2u))_+$.
The expected counting measure of these residual masses is
a unit atom at one plus $\dd u/u$ on $(0,1)$, since the negative
logarithms of the successive uniform factors are exponential
of mean one. Thus the probability of a fragment above $1/2$ is
\[
                  \frac12+\int_{1/2}^1
                      \left(1-\frac1{2u}\right)\frac{\dd u}u
                  =\log 2 .
\]
Independence of the list and the vanishing parity bias give
\eqref{eq:first}. This computation uses only the model.
The issue is to obtain its joint predictions for the values
on individual lines.

\subsect{Common divisors of the coordinates}
The repeated primes let us keep one more observation,
the integer $(n,m)$. Its model is
\[
           G_m^*=\prod_{p\mid m}p^{\min(v_p(U_p),v_p(m))}
\]
using the same $U_p$ as in \eqref{eq:locals}.

\begin{cor}\label{cor:gcd}
In \eqref{eq:error} add $(n,m)$ and $G_m^*$ to the respective
discrete data, with unrestricted dependence on this argument.
Then \eqref{eq:forms} holds for some $\delta>0$ depending
on $Q,B,D,\eps$, and \eqref{eq:thin} holds under $(\mainH_F)$.
Corollary~\ref{cor:max} holds for these observations as well.
\end{cor}

\begin{proof}
For $p\nmid a$ one has
\[
   v_p((n,m))=\min(v_p(m),\lfloor v_p(Q(n,m))/2\rfloor).
\]
Indeed if $v_p(n)<v_p(m)$ then $an^2$ is the unique term
of smallest valuation, and otherwise use homogeneity.
The right hand side is read from $m,D(Q(n,m))$ alone.
The same reasoning works in the local model.
In particular, when $a=1$ the original bounds apply directly.

For the finitely many $p\mid a$ truncate the valuations of
the gcd at a large fixed $k_0$. An error requires $p^{k_0}\mid n$,
of cost at most $p^{-k_0}+O(1/N)$ after normalization and at
most $p^{-k_0}$ in the model. By finite differences of the
divisibility indicators it suffices to impose $d\mid n,m$
for finitely many fixed $d$ supported above primes of $a$.
For $d\mid m$ put $n=dn'$, $m=dm'$ and use the theorem
without the extra observation at scales $N/d,H/d$.
The part of the gcd away from $a$ can still be read from
$m$ and the new repeated primes. The observation is evaluated
on the value $d^2 Q(n',m')$. Its discrete data follow from
those of $Q(n',m')$, since all $p\mid d$ are below the
valuation cutoff. In the list one may ignore this multiplication
at cost $O_d(1/L)$ in $\ell^1$, by the sum of the inserted
logs and the change of denominator. Use $2B$ at the new
scale and couple the Poisson means as in Corollary~\ref{cor:max}.

In the model, divisibility by $d$ in the first coordinate
has mass $1/d$, the same factor as in the count by normalization
at $N/d$ on $I/d$. Conditionally each $U_p$ is distributed as
$dU_p'$ for independent Haar uniform $U_p'$. Write $V'_p$ for
the resulting valuations of $Q(U_p',m')$ before multiplication
by $d^2$. Multiplication adds
\[
            c_d=\#\{p\mid d:V'_p=0\},\qquad 2\Omega(d)
\]
to the distinct and total counts, respectively. Their
difference increases by exactly $2\Omega(d)-c_d$, as required
by the new integer of repeated primes. The first count is
now $\Pi+c_d$. Conditional on all $U_p'$, replace it by
$\Pi$ while keeping the new difference. This costs
$O_d(1/\sqrt\ell)$ in total variation by unimodality and
Stirling's formula, as detailed in Section~\ref{sec:law}.
This last comparison is needed even at fixed Poisson mean.

Choose $k_0$ first for the required accuracy and then apply
the bounds for the finitely many $d$ with sufficiently small
fixed accuracy. The union of the exceptions satisfies the
stated bounds, reducing $\delta$ if necessary to allow for the
fixed change of scales. The dyadic argument is unchanged.
\end{proof}

\section{Two ways to transfer one law}\label{sec:road}

\subsect{Comparisons}
Billingsley \cite{Bill} proved the limiting law of the large
prime factors of a uniform integer. Arratia, Kochman and Miller
\cite{AKM} give extensions by joint intensities.
Bharadwaj and Rodgers \cite[Proposition 3, Theorem 7 and
Lemma 8]{BR} obtain the full limit at level of distribution
one and correlations with restricted support at a positive
level. For a fixed irreducible quadratic their elementary level
is $1/2$. Counting roots modulo divisors up to $N$ for a value
of order $N^2$ leaves out, for instance, the range needed
to compute the probability of a factor larger than $\sqrt k$.
Moreover a limiting law for normalized logarithms alone cannot
test the parity of the number of factors.

For an integer sampled with harmonic weights, Bernal, Flores
and Jaramillo \cite[Theorem 2.1 and Lemma 3.3]{BFJ} give
an attenuated Poisson--Dirichlet limit. In our calculation
a harmonic sample occurs as a cofactor. Restoring a marked
prime fills the missing mass. For a uniform integer,
Ford \cite[Theorem 1]{FPois} gives joint Poisson estimates
in total variation for counts on disjoint sets of primes.
Here the two counts refer to the same factors, and the
identity of the repetitions is retained. For the integers
$p-1$ with $p$ prime, see OpenAI \cite{OAI} on the ranked
sizes and Kang \cite[Theorems 1.2 and 1.3]{Kang} on their
joint law with factor counts modulo fixed integers, under
Assumption 1.1 there. These comparisons concern the laws
being sought. We use no theorem on shifted primes.

For polynomial Chowla with varying coefficients see Browning,
Sofos and Ter\"av\"ainen \cite[Theorem 1.5]{BST} and, for
random binary forms, Diao \cite[Theorem 1.2]{Diao}.
Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorem 1.3]{GMPP} sum $\mu(n^2+h)$ over an interval of
shifts $h$. See also \cite[Theorem 1.1]{PoulyTr} on varying
only the constant term. An exceptional set of shifts with
convergent sum of reciprocals can contain every positive square.
Here the second coordinate can enter both the linear and
the constant term.

For a fixed form, Helfgott \cite[Theorem 4.2]{Helfgott}
estimates the sum of $\lambda(Q(n,m)L_1(n,m))$ for a linear
form $L_1$, over a lattice coset in a convex region in
$[-N,N]^2$. Taking $L_1=m$ gives a particular weight on
the lines. The bound includes a term $O_A(N^2/(\log N)^A)$
which exceeds the area at $H=N^{1/3}$. See also Lachand
\cite{Lachand} on smooth values of a quadratic and a linear
form.

The estimate closest to Theorem~\ref{th:forms} for the signs is
\cite[Theorem 1.2]{PoulyLines}, for $n^2+m^2$. It has a quantitative
bound at the cubic threshold. We use the bilinear estimate
of that paper and give the reduction to exactly its pairing
in Section~\ref{sec:residual}. The new law also covers real
quadratic fields and ideal classes without a global generator.
In \cite[Theorems 1.5 and 1.7]{PoulyRoots} the argument of a
fixed univariate quadratic was selected by a divisor condition.
Here all arguments of a line are retained.
The selection of a prime by its logarithm is related to
the calculation there and to size-biased sampling in the
Poisson process of Arratia, Barbour and Tavar\'e \cite{ABT}.

For angular averages of multiplicative functions on Gaussian
ideals see Ku\'s \cite{Kus}. Burgin and Giannitsi
\cite[Theorems A and B, Section 5]{BG} prove convergence
in sectors of subpolynomially shrinking widths. Their
Question 5.1 asks about the ergodic averages associated with
the total number of Gaussian prime factors at all sector
widths above the critical scale by a fixed power.
See Corollary~\ref{cor:sector} and \eqref{eq:four} for
the precise comparison. Chandler \cite[Theorems A and B]{Chandler}
uses the recent result asserted in \cite{OAI386} to study primes
in very thin regions, in particular primes $n^2+m^2$ with
$m\ll\log(n^2+m^2)$. Theorem~\ref{th:box} concerns the law
of factors on the entire population. It gives no asymptotic
for the prime values, which have vanishing relative mass.
We use the numbering of the cited preprint versions.

\subsect{Where a probability law enters}
Write $aQ(n,m)$ as an ideal norm. To test the largest factors,
place their logarithms in a fixed fine partition on the scale $L$.
Each large prime then gives a short list of possible positions,
but there is no comparable way to round a parity test. We keep
the exact total count in the intermediate range of primes.
A profile will record these data and the very small prime factors.
One prime in the large range is marked and given weight
$(\log p)/L$. Sections~\ref{sec:field}--\ref{sec:transfer}
give the coordinates, the profiles and the precise analytic
statements to be proved.

After transfer, a line of second coordinate $j$ has a density
$\Sigma_j(\ra)$ on ideals $\ra$. It retains the full local
effect of $j$, including its prime divisors. Consider first
the case with no restriction on the first coordinate.
If $\ra=\rb\rp$ and the marked prime $\rp$ has rational prime
norm $p$ away from the modulus of that density, then
$\Sigma_j(\ra)=\Sigma_j(\rb)$. Consequently the part with
norm at most $X$ suggests the calculation
\[
  \frac1X\sum_{\rb}\Sigma_j(\rb)
      \sum_{\NN\rp\le X/\NN\rb}\frac{\log\NN\rp}{L}
             \ \leadsto\ \frac1L\sum_{\NN\rb\le X}
                         \frac{\Sigma_j(\rb)}{\NN\rb}.
\]
The right hand side is a product of local probabilities with a
cutoff on the sum of the logarithms. A second range of primes
contributes a nearly Poisson count, wide enough to absorb small
integer translations while preserving $\Omega-\omega$.
Sections~\ref{sec:mark}--\ref{sec:assemble} justify this
calculation including the lost mass. In particular we need
no estimate for the exceptional factorizations on a single
line before the transfer.

\subsect{Why two estimates are useful}
Without a hypothesis on zeros we require primes in two small,
separated ranges of powers of $X$. Their absence costs arbitrarily
little in the preceding probability calculation.
One of the primes saves logarithms in an angular sum. The other
lets us put the remaining factors into two groups even close
to the obstruction of three equal lengths. The argument for
a line weight then separates periodic components of small
denominator from a remainder. Sections~\ref{sec:period}--%
\ref{sec:rebuild} prove the first transfer. The required
zero-free region is discussed in Appendix~\ref{sec:strip}.

For the conditional proof we use instead all reduced fractions
of denominator up to about $\sqrt H$. The frequencies from
the finite part of a Hecke character and its angle now occur
together. The grouping by restriction to rational integers in
Section~\ref{sec:scalar} keeps the gain from both.
The explicit formula, applied twice with different tests,
replaces each large prime by a much shorter sum in a majorant.
The two lists of intermediate primes then give an estimate on
the critical line with logarithmic exponent $\alpha$.
Sections~\ref{sec:majorant}--\ref{sec:circle} prove the
second transfer. Keeping only the denominator one calculation
gives the Gaussian rectangle in Section~\ref{sec:rectangle}.

\section{Lines in a quadratic field}\label{sec:field}

\subsect{The two coordinates}
Let $\OO=\Z+\Z\omega$ be the full ring of integers of $F$,
with $\Imp\omega>0$ in the imaginary case and
$\omega>\bar\omega$ in the real case. For $z=x+\omega y'$
write $[z]_1=x$, $[z]_2=y'$. Choose the square root so that
\[
           (b+\sqrt\Delta)/2=r_0+s_0\omega,\qquad
                   r_0,s_0\in\Z,\quad s_0>0 .
\]
This is possible since the element is a root of $T^2-bT+ac$.
Then
\begin{equation}\label{eq:coord}
 z=an+r_0m+\omega s_0m,\quad
      \NN z=a Q(n,m),\quad j=s_0m,\quad x\equiv t=r_0m\bmod A,
                    \qquad A=a .
\end{equation}
We use $\NN$ for field norm on elements and positive norm on
ideals, always indicating an ideal generated by $z$ by $(z)$.
With $C_Q$ large the elements in \eqref{eq:coord} are totally
positive in the real case.

We first work with fixed $A\ge1$ and $t\bmod A$, and
$1\le j\le M$ where $M=s_0H\le c_0N$. The set of values of
$x/N$ in \eqref{eq:coord} is in a fixed compact subinterval
of $(0,\infty)$. Allow a slightly larger such interval for
the support of a smooth test $C(x/N)$. We take $c_0$ small
enough that for $|y'|\le 2M$ we remain in the stated component,
the norm is comparable with $N^2$, and the derivative of
$\NN(x+\omega y')$ with respect to $x$ is $\gg N$.
Take $C_0$ large enough that all norms here are less than $X$.
We work with fixed $F,A$ and omit such dependences in estimates.
Write $\e(t)=\exp(2\pi i t)$.

For an element with positive norm let
\[
     R=\NN z,\qquad
       \theta=\arg z\quad\text{or}\quad
                \theta=\tfrac12\log(z/\bar z),
\]
in the complex plane or in the positive quadrant of the two
real embeddings, respectively. In the first case use all units
and the ordinary class group. In the second use totally positive
units and the narrow class group. Denote the number of these
classes by $h_F$ and the period of the angles of the units by $P$.
It is $2\pi/\#\OO^\times$ in the first case and $\log\epsilon_F$
for a generator $\epsilon_F>1$ of the totally positive units in
the second. The Jacobian and the ideal count are
\begin{align}
  \dd x\,\dd y'&=c_F\dd R\,\dd\theta,\qquad
  c_F=\frac1{2\Imp\omega}\quad\text{or}\quad
                 \frac1{\omega-\bar\omega},\label{eq:jac}\\
   \#\{\ra:\NN\ra\le T\}&=\rho_F T+O_F(\sqrt T+1),
                \qquad \rho_F=h_F P c_F .\label{eq:count}
\end{align}
Here and below unconstrained ideals are integral and nonzero.
For \eqref{eq:count} take a fixed integral ideal $\rB$ in the
inverse class. Each $\ra$ in the class corresponds to one
generator of $\rB\ra$ in the lattice $\rB$ with angle in
a half-open period. This lattice has index $\NN\rB$.
The bound on the norm of the generator is $T\NN\rB$.
Counting with a boundary error in this bounded sector gives
\eqref{eq:count}, also for real fields.

\subsect{Finite parts and angular types}
For a positive integer $q_1$ put $G_{q_1}=(\OO/(q_1))^\times$
and let $\chi$ be a character of this group. Call $\xi$
admissible if
\begin{equation}\label{eq:unit}
             \chi(u)e^{i\xi\theta(u)}=1
                  \qquad (u\ \text{a unit as above}).
\end{equation}
In the imaginary case take $\xi$ integral. The admissible $\xi$
form a translate of $(2\pi/P)\Z$. The prescription
\begin{equation}\label{eq:hecke}
           \Psi((z))=\chi(z)e^{i\xi\theta(z)}
\end{equation}
on principal ideals prime to $(q_1)$, with positive generators
in the real case, extends to $h_F$ characters on ideals prime
to $(q_1)$. Indeed these ideals represent all the classes by
approximation, and one can extend a character over a finite
abelian quotient by adjoining one generator at a time and
taking roots in the circle group. The extensions differ by
class characters.

In $(\mainH_F)$ we require the zeros in the open critical strip
of the primitive Hecke $L$-functions inducing all nonprincipal
$\Psi$ in \eqref{eq:hecke}, for every $q_1$, to have real
part $1/2$. We use unitary normalization, and call only the
trivial character at $\xi=0$ principal. In particular real
quadratic fields require the logarithmic angular frequencies
just described. We use the standard analytic theory of these
functions, including the prime ideal theorem for the fixed
field, the functional equation, the zero count on unit intervals
and the explicit formula. See \cite[Chapter 5]{IK} and
\cite[Sections 1.1 and 2]{KOP}. The finite conductor divides
$(q_1)$. The archimedean factors have shifts $|\xi|/2$
in a complex gamma factor, or imaginary shifts
$\xi/2,-\xi/2$ in two real gamma factors with parities
zero or one, up to interchanging the embeddings.

\subsect{Keeping an extracted ideal}
A finite phase on $z$ may be needed after the factors of $(z)$
above $q_1$ have been separated. Write
\[
                   (z)=\rd\rn,\qquad (\rn,(q_1))=1 .
\]
There is $\delta\in\rd$ generating $\rd/q_1\rd$ as a free
module of rank one over $\OO/(q_1)$, by the local principal
ideal property and the Chinese remainder theorem. Then
$z\equiv\delta v\bmod q_1\rd$ with $v\in G_{q_1}$.
We can thus expand any function of $z\bmod(q_1)$ in
characters $\chi(v)$.

For fixed $\rd$ and admissible $\xi$, the expression
$\chi(v)e^{i\xi\theta(z)}$ is independent of the chosen
generator. For $\rn$ in the required class it equals a constant
of modulus one times $\Psi(\rn)$ for each extension. To see
this, divide by the expression for a reference ideal
$\rn_0$ in the same class and use \eqref{eq:hecke} on
$\rn/\rn_0$. Averaging these expressions with their respective
constants over the extensions imposes that class by
orthogonality. For the principal extension the constant
is one.

For a smooth test of $R$ and $\theta$ sum over the generators
of the ideal. Expansion in angle with \eqref{eq:unit} gives
the coefficient
\begin{equation}\label{eq:angular}
       \frac1P\int W(R,\theta)e^{-i\xi\theta}\dd\theta
\end{equation}
for the term $\chi(v)e^{i\xi\theta(z)}$. The integral is over a
full turn in the complex case and over the real line in the
other case. This follows by the finite unit sum or by Fourier
series on a period after twisting by one admissible frequency.
The coefficient of a single extension has the further
factor $1/h_F$. This argument does not require either $\rd$
or $\rn$ to be principal.

\section{The local density of a line}\label{sec:units}
In this section and the next take
\[
  Y=L^{\max(1,B)},\qquad
  D_j=A j\,\lcm(1,2,\ldots,\lfloor Y\rfloor)^2 .
\]
This choice makes $y\le Y$ in both theorems for large $N$.
The square gives extra precision when comparing valuations.
There will be no estimate polynomial in $D_j$.
For any ideal $\rf$ write
$G_{\rf}=(\OO/\rf)^\times$ and $\vp_F(\rf)=|G_{\rf}|$,
using the integer subscript for a modulus generated by an
integer. The unit ideal has trivial group of order one.

For an ideal $\ra$, let $\delta$ be a local generator as in
Section~\ref{sec:field}, now for $\ra/D_j\ra$. Put
\begin{equation}\label{eq:sigma}
  \Sigma_j(\ra)=
       \frac{D_j}{\vp_F((D_j))}
          \sum_{v\in G_{D_j}}
             \ind_{[\delta v]_2\equiv j\bmod D_j}
             \ind_{[\delta v]_1\equiv t\bmod A}.
\end{equation}
The parameters $A,t$ are suppressed. This is nonnegative
and independent of the choice of generator.
We need the expression obtained by separating its frequencies.

For $h\bmod q$ coprime to $q$ and $c\bmod A$ set
\begin{equation}\label{eq:gamma}
  \Gamma_{q,h,c}(\ra)=
       \frac1{|G_{Aq}|}\sum_{v\in G_{Aq}}
        \e\left(\frac{h[\delta v]_2}q+\frac{c[\delta v]_1}A\right),
\end{equation}
using a local generator modulo $Aq$. Any multiple of both
$q$ and $A$ in place of $Aq$ gives the same average, by
surjectivity on units. In particular
\begin{equation}\label{eq:gammaexp}
 \Sigma_j=\frac1A\sum_{c\bmod A}\e(-ct/A)
      \sum_{q\mid D_j}\ \st_{h\bmod q}
                  \e(-hj/q)\Gamma_{q,h,c} .
\end{equation}
The star restricts to units, with the single term zero at
$q=1$. The density in \eqref{eq:sigma} will arise from
adding the principal parts of many character expansions.
We first control partial sums in \eqref{eq:gammaexp}.

\begin{lem}\label{lem:gamma}
For a constant $C_1$ depending on $F,A$,
\begin{align}
 \frac1X\sum_{\NN\ra\le X}\abs{\Gamma_{q,h,c}(\ra)}
                 &\ll \frac{C_1^{\omega(q)}}{q^2},\label{eq:g1}\\
 \frac1X\sum_{\NN\ra\le X}
     \abs{\st_{h\bmod q}\e(-hj/q)\Gamma_{q,h,c}(\ra)}
                 &\ll \frac{C_1^{\omega(q)}(q,j)}{q^2}.\label{eq:g2}
\end{align}
The second estimate holds for every $j$ and does not
require $q\mid D_j$.
\end{lem}

\begin{proof}
The pairing $[zw]_2$ on $\OO$ has matrix of determinant
$-1$ in the basis $1,\omega$, and
$[z(\omega-\Tr\omega)]_2=[z]_1$. The additive character
of $z$ in \eqref{eq:gamma} before multiplication by $\delta$
has conductor ideal
\[
   \rf=(Aq)/\big((Aq),(\gamma)\big),\qquad
            \gamma=Ah+qc(\omega-\Tr\omega).
\]
Here the conductor is the largest ideal on which the additive
character is trivial. If $p^v\Vert q$ and $v>v_p(A)$, then
$\gamma/p^{v_p(A)}$ is a unit at every place above $p$.
Thus $(p^v)$ divides $\rf$ and
$q^2/A^2\le\NN\rf\le A^2q^2$. Inclusion and exclusion on
the units gives
\begin{equation}\label{eq:ramideal}
 \Gamma_{q,h,c}(\ra)=\frac1{\vp_F(\rf)}
       \sum_{\rd\mid(\rf,\ra)} \mu_F(\rf/\rd)\NN\rd ,
\end{equation}
where $\mu_F$ is the ideal M\"obius function.
In fact the sum over multiples of $\rf/\rd$ modulo $\rf$
is zero unless $\rd\mid(\delta)$, in which case it is
$\NN\rd$. The valuations of $(\delta)$ truncated at $\rf$
agree with those of $\ra$ there.
By \eqref{eq:count} the number of multiples of $\rd$ up to
$X$ is $O_F(X/\NN\rd)$, also if $\NN\rd>X$.
There are at most $4^{\omega(Aq)}$ nonzero terms, and the
Euler factors for $\NN\rf/\vp_F(\rf)$ are bounded. This proves
\eqref{eq:g1}.

Group the $h$ by their residue modulo $g=(q,A)$. For any
two in one class, $h$ and $h_0$, there is an integer unit
$B_h$ modulo $Aq$ satisfying
\begin{equation}\label{eq:bh}
               B_h\equiv h/h_0\bmod q,\qquad
               B_h\equiv 1\bmod A .
\end{equation}
Multiplying $v$ by $B_h$ shows that $\Gamma$ is constant
on the class. By additive orthogonality the sum of the
phases $\e(-hj/q)$ over that class is bounded by the maximum
of $|c_q(j-vq/g)|$ over $v\bmod g$, where $c_q$ is the
Ramanujan sum. This is at most $g(q,j)$ since
$(q,j-vq/g)$ divides $g(q,j)$. Summing at most $A$ classes
proves \eqref{eq:g2}.
\end{proof}

We record three consequences. In \eqref{eq:gammaexp} replace
$q\mid D_j$ by $q\le T$. Against any weight on ideals of
norm $\le X$ bounded by one, divided by $X$, the resulting
error is bounded up to constants by
\begin{equation}\label{eq:tails}
  \sum_{q\nmid D_j}\frac{C_1^{\omega(q)}(q,j)}{q^2}
       +\sum_{q>T}\frac{C_1^{\omega(q)}(q,j)}{q^2}.
\end{equation}
Writing $d=(q,j)$, the first sum is
\[
 \ll Y^{-1/2}\sum_{d\mid j} C_1^{\omega(d)}/d=o(1)
\]
uniformly for $j\le M$. Indeed $q/d>\lfloor Y\rfloor$
for these terms, $\sum_n C_1^{\omega(n)}n^{-3/2}<\infty$,
and the divisor sum is $\ell^{O(1)}$ by the Euler product.
Use Mertens up to $L$ and at most $O(L/\log L)$ primes of
$j$ above $L$. The second sum is
$\ll T^{-1/2}\sum_{d\mid j}C_1^{\omega(d)}/\sqrt d$,
which is $o(1)$ as $M\to\infty$ if $T\ge\sqrt M/2$.
Finally for smaller $T$ we have
\begin{equation}\label{eq:tailmean}
 \sum_{j\le M}\sum_{q>T}
     \frac{C_1^{\omega(q)}(q,j)}{q^2}
 \le M\sum_{q>T}\frac{C_1^{\omega(q)}\tau(q)}{q^2}
                    \ll M T^{-1/2}
\end{equation}
by summing $\sum_{d\mid(q,j)}\vp(d)$. These bounds allow us
to use the same local experiment for both transfers.

\section{Positive weights for the factor counts}\label{sec:profiles}
The transfer estimates must work for tests chosen after the
line is known. We describe a collection of nonnegative weights
on ideals, defined before the line is specified. We call the
index of such a weight a profile. Its information will suffice
for all the tests up to a small error.

Fix an accuracy $0<\epsilon_0<1/10$ and put $a_0=1/100$.
All the parameters in this section are fixed independently
of $N$. Choose $0<\nu<a_0/2$ small compared with $\epsilon_0$.
Choose positive $\lambda_1,\lambda_2,\kappa$ with
\[
  4\lambda_1<1/100,\qquad 4\lambda_2<\lambda_1,\qquad
             \kappa<\min(\lambda_2,\nu).
\]
We will make $\lambda_1$ small, then $\lambda_2/\lambda_1$
small, then $\kappa/\nu$ small. The reason for the two intervals
\begin{equation}\label{eq:reserved}
                [4\lambda_1,1/100],\qquad [4\lambda_2,\lambda_1]
\end{equation}
will appear in Section~\ref{sec:lengths}. For a prime of
rational prime norm $p$ its position is $\log p/L$.

\subsect{Three ranges}
Consider ideals $\ra$ of norm at most $X$ and factorizations
\begin{equation}\label{eq:dec}
          \ra=\rh\rs_1\rs_2\prod_{i\in\cJ}\rp_i
\end{equation}
as follows. The cut between the first two ranges is on
rational primes, so both prime ideals over a split prime
always belong to the same range.
\begin{enumerate}
\item The ideal $\rh$ is the entire part above primes $p\le Y$.
Let $\rh_0$ be its part above $p\le y$. Require
\begin{equation}\label{eq:smallh}
             \NN\rh\le Y^{C_*},\qquad \NN\rh_0\le y^{C_*}
\end{equation}
for a large fixed $C_*$. Write $\rh=(g)\rh'$ where $\rh'$
is primitive, meaning divisible by no $(d)$ with integer
$d>1$. We also require
\begin{equation}\label{eq:gcut}
                 g\le(\log(3M))^{C_*}.
\end{equation}
For $y<p\le Y$ allow $v_p(\NN\rh)$ equal to zero or one,
or equal to two with $p\mid g$. This makes the repeated
primes above $y$ in this first range readable from $g$.
We justify both restrictions in Section~\ref{sec:law}.
\item Each $\rs_i$ has squarefree rational norm supported on
$(Y,X^\kappa]$ and $\NN\rs_i\le X^\nu$.
They are ordered and may have common prime factors.
Write $r=\Omega(\NN\rs_1)+\Omega(\NN\rs_2)$ and require
\begin{equation}\label{eq:rcount}
                         |r-\ell|\le C_*\sqrt\ell .
\end{equation}
\item Partition $[\kappa,1]$ into finitely many intervals of
length at most $\zeta$, including the endpoints of
\eqref{eq:reserved} among the division points.
For each interval take a smooth function $\Phi_i$ supported
in its interior, between zero and one and equal to one apart
from thin strips at the endpoints. Use at most one $\rp_i$
of rational prime norm in each interval, with weight
$\Phi_i(\log\NN\rp_i/L)$. Write $\cJ$ for the occupied
intervals. Each of the two ranges \eqref{eq:reserved} must have
an occupied interval.
\end{enumerate}
The mesh $\zeta$ is taken small after $\kappa$, and then
the boundary strips are taken sufficiently thin.
An ideal with no such factorization will have weight zero.

\subsect{The mark and the two lists}
Designate one $i_*\in\cJ$ and give the representation the weight
\begin{equation}\label{eq:weight}
       2^{-r}\frac{\log\NN\rp_{i_*}}L
                         \prod_{i\in\cJ}\Phi_i(\log\NN\rp_i/L).
\end{equation}
Let $W(\ra)$ be the sum over factorizations and choices of the
mark. Then
\begin{equation}\label{eq:positive}
                      0\le W(\ra)\le1\qquad(\NN\ra\le X).
\end{equation}
In fact the total logarithmic weight of the possible marks is
at most $\log\NN\ra/L$. The two lists have at most $2^r$
possible assignments of the $r$ prime factors.
If a rational prime above $Y$ occurs twice, a representation
is possible only when the two occurrences are split between
the two lists. There are at most two choices for this pair
instead of four, so $W(\ra)\le1/2$ in this case.
The lists let us keep an exact count without placing an
arithmetic coprimality condition across two polynomials.

For $A\mid\NN\rh$ record $\omega(\NN\rh/A)$ and
$\Omega(\NN\rh/A)$. Use a separate symbol if this divisibility
fails. A profile $\iota$ records these data, the ideal $\rh_0$,
the content $g$, $r$, $\cJ$ and $i_*$. Write $U_\iota(\ra)$
for its total weight. In particular $\sum_\iota U_\iota=W$.
For each fixed $g$ there are
\begin{equation}\label{eq:profiles}
 \begin{cases}
    L^{O(1)} & (y=L^B),\\
    \exp(O(\sqrt\ell)) & (y=\exp(B\sqrt\ell))
 \end{cases}
\end{equation}
profiles. Indeed the counts for $\rh$ are $O(\ell)$, the
number of possible $\rh_0$ is $O(y^{C_*})$ by \eqref{eq:count},
and the interval choices cost a constant. For $y=L^B$ the
total number, including $g$, is still a fixed power of $L$.
The conditional calculation will keep a factor $1/g$ in its
main error estimate.
For purposes of convolution $U_\iota$ always denotes the sum
of the weights given by the factors in \eqref{eq:dec}, prior
to imposing the total norm bound by a separate test.

\subsect{Reading a test from a profile}
For a compatible profile add $r+\#\cJ$ to each recorded count.
Read the valuations from $\NN\rh_0/A$, use
\[
           D(\NN\rh_0/A)\prod_{\substack{p\mid g\\p>y}}p
\]
for the integer recording repetitions, and sort the midpoints
of the occupied intervals, padding with zeros. Denote the
resulting arguments of $f\in\FF_y$ by $\cA_\iota$. Put
$f(\cA_\iota)=0$ for an incompatible profile.
For $\NN\ra\asymp N^2$, $A\mid\NN\ra$, in the absence of
a repeated prime above $Y$ all the discrete arguments are
exact. The list error in $\ell^1$ is at most
\begin{equation}\label{eq:listcost}
                        2\nu+2\zeta/\kappa+o(1).
\end{equation}
Indeed, the factors omitted have log norm at most
$2\nu L+C_*\log Y$, the number of large factors is at most
$1/\kappa$, and replacing $\log(\NN\ra/A)$ by $L$ costs
$O(1/L)$ in the list. Sorting does not increase the sum of
paired absolute differences. Thus, for the indicated norms,
\begin{equation}\label{eq:unweight}
 \abs{ f(\cA(\NN\ra/A))-
                    \sum_\iota U_\iota(\ra) f(\cA_\iota)}
       \le 3(1-W(\ra))+2\nu+2\zeta/\kappa+o(1).
\end{equation}
In the repeated case use $1+W\le3(1-W)$.
We will control $1-W$ by first transferring the positive
sum $W$ itself.

\section{The estimates to be proved}\label{sec:transfer}

Let $T_j$ be the density of the image of $C(u)\dd u$
under $u\mapsto \NN(u+\omega j/N)$, on the support specified
in Section~\ref{sec:field}. Here $j$ in $T_j$ can be any real
number with $|j|\le 2M$. To obtain the density at a value in
the image, divide $C$ at its preimage by the positive
derivative of this map.
It is a smooth compactly supported test away from zero and
\begin{equation}\label{eq:density}
                 \int T_j(w)\dd w=\int C(u)\dd u .
\end{equation}
All fixed order derivatives in $w$ and $j/M$ are uniformly bounded.
For each profile put
\begin{align}
  \sA_j(U_\iota)&=\frac1N\sum_{x\equiv t\bmod A}
                     C(x/N)U_\iota((x+\omega j)),\label{eq:Aj}\\
  \sB_j(U_\iota)&=\frac1{\rho_F N^2}\sum_{\ra}
                 T_j(\NN\ra/N^2)\Sigma_j(\ra)U_\iota(\ra).
                                                  \label{eq:Bj}
\end{align}
We retain $C$ and the class $t$ implicitly. The sum of the
absolute errors is
\begin{equation}\label{eq:sumerror}
      \cR_j(C)=\sum_\iota\abs{\sA_j(U_\iota)-\sB_j(U_\iota)} .
\end{equation}

\begin{prop}[Unconditional transfer]\label{prop:uncond}
Take $y=L^B$ and fixed profile parameters as above.
There exists $\delta>0$ such that if $M\ge N^{1/3-\delta}$,
then, for each fixed $D>0$, any set of $S$ ordinates in
$[1,M]$ satisfies
\begin{equation}\label{eq:uncond}
                    \sum_{j\ \mathrm{in\ the\ set}}\cR_j(C)
                          \ll_D M L^{-D}+o(S).
\end{equation}
\end{prop}

\begin{prop}[Conditional transfer]\label{prop:cond}
Assume $(\mainH_F)$ and take $y=\exp(B\sqrt\ell)$.
For fixed profile parameters and $M\to\infty$, any such set
satisfies
\begin{equation}\label{eq:cond}
    \sum_{j\ \mathrm{in\ the\ set}}\cR_j(C)
        \ll \sqrt S\,M^{1/4}(\log(2M))^{1/8}
                       L^\alpha\exp(C'\sqrt\ell)+o(S).
\end{equation}
\end{prop}

In both statements the error written $o(S)$ is uniform over
the sets, and constants may depend on the fixed parameters
and the smooth test. We prove the first proposition in
Sections~\ref{sec:period}--\ref{sec:rebuild} and the second
in Sections~\ref{sec:scalar}--\ref{sec:circle}.
The normalization in \eqref{eq:Bj} has a geometric explanation.
At fixed $R=N^2w$, \eqref{eq:jac} implies for any smooth $G$
in the range of $y'/M$ under consideration that
\begin{equation}\label{eq:normal}
 \frac1{h_F P}\int C(x/N)G(y'/M)\dd\theta
       =\frac{M}{\rho_F N}
                      \int G(v)T_{Mv}(w)\dd v .
\end{equation}
To verify it, integrate against a test of $w$ and use
$x=Nu$, $y'=Mv$. Thus the principal extension gives precisely
the radial factor in \eqref{eq:Bj} after division by $N$
and extraction of a single ordinate. The local density
requires the separate summation in \eqref{eq:gammaexp}.

\subsect{The calculation common to the two estimates}
For $j=s_0m$ and the class in \eqref{eq:coord}, we will prove
uniformly for $f\in\FF_y$ that
\begin{equation}\label{eq:prob}
   \sum_\iota f(\cA_\iota)\sB_j(U_\iota)
        = \frac{\int C}A\EE f(\cB_m)+O_C(\epsilon_0)+o(1).
\end{equation}
The parameters of Section~\ref{sec:profiles} can be chosen
for any given $\epsilon_0$, independently of $m,N$. The
constant in the first error is independent of $\epsilon_0$,
and the second error can depend on all these choices.
The computation will apply also to $F=\Q(i)$ with
$\Sigma_j=1$, $A=1$ and the local variables of the box.

\section{Marking one prime and computing the local law}\label{sec:mark}

\subsect{A product probability on ideals}
Let $\Prb_0$ give an ideal $\rb$ with factors above rational
primes at most $X$ mass $1/(Z_X\NN\rb)$, where
\begin{equation}\label{eq:ZX}
        Z_X=\prod_{p\le X}\prod_{\rp\mid(p)}
                         (1-1/\NN\rp)^{-1}\asymp_F L .
\end{equation}
This product estimate follows from Mertens' theorem in fixed
progressions. The exponents of the prime ideals are independent
geometric variables with
$\Prb_0(v_{\rp}\ge k)=(\NN\rp)^{-k}$.
There is no bound yet on the total norm. Put
\begin{equation}\label{eq:Pm}
                        \dd\Prb_m=A\Sigma_j(\rb)\dd\Prb_0 .
\end{equation}
This too is a probability, a product over rational primes.
Indeed a uniform element of $\OO\otimes\Z_p$ has the prime
ideal valuations just specified at $p$. Given the valuations,
its unit part is uniform in the local units. All prime
divisors of $D_j$ are at most $X$. By the Chinese remainder
theorem, $\Sigma_j(\rb)/D_j$ is the conditional probability of
the two congruences in \eqref{eq:sigma} given the valuations,
whereas their original probability is $1/(A D_j)$.
Consequently under \eqref{eq:Pm} we may use local elements with
independent coordinates uniform in
\begin{equation}\label{eq:localclass}
                      t+A\Z_p,\qquad j+D_j\Z_p
\end{equation}
at each prime. In particular $A\mid\NN\rb$ almost surely
by \eqref{eq:coord}. In the box case take $\Prb_0$ itself,
using two unrestricted coordinates throughout.

\begin{lem}\label{lem:local}
The following estimates are uniform in the specified lines.
\begin{enumerate}
\item Above rational primes $p>Y$ one can couple $\Prb_m$
and $\Prb_0$ with probability $1-o(1)$ of full agreement.
\item For $2\le u\le Y$ the part above $p\le u$ has expected
log norm $O_Q(\log u)$ and expected $\Omega$ of its norm
$O_Q(1+\log\log(3u))$ under either law.
\item Under $\Prb_m$ one can couple the valuations of
$\NN\rb/A$ at all $p\le Y$ to those in \eqref{eq:locals}
at cost $o(1)$ in probability. The probability of any
valuation at least two above $Y$, for either the ideal norm
or the model in \eqref{eq:locals}, is $o(1)$.
\end{enumerate}
The analogous assertions hold for the two-coordinate model.
\end{lem}

\begin{proof}
For large $N$ the only $p>Y$ affected by \eqref{eq:localclass}
divide $j$. For such $p$ the second coordinate vanishes
modulo $p$, and the first is unrestricted. A nontrivial
ideal valuation occurs with probability $1/p$, and with
probability at most $2/p$ under $\Prb_0$. Use
\[
           \sum_{p\mid j,\ p>Y}1/p\ll L/(Y\log Y)=o(1).
\]
For the second assertion, at a fixed second coordinate
the probability of a norm divisible by $p^k$ is bounded by
\begin{equation}\label{eq:val}
                    2p^{v_p(A)-\lceil k/2\rceil}.
\end{equation}
At a split prime one of two linear factors must be divisible
by $p^{\lceil k/2\rceil}$, each fixing one class for the first
coordinate. At an inert or ramified prime the required local
ideal meets $\Z_p$ in $p^{\lceil k/2\rceil}\Z_p$, giving
the same bound. Sum over $k$ and use Mertens' estimates.
The proof also applies to the unrestricted coordinates.

For $p\le Y$ couple the first coordinate in
\eqref{eq:localclass} to $r_0m+A U_p$. Changing the second to
$j$ leaves the norm divided by $A$ unchanged modulo
$p^{2\lfloor\log Y/\log p\rfloor}$. This quotient is
$p$-adically integral, and after the change it is $Q(U_p,m)$.
If the valuations differ, one is strictly greater than
$2\lfloor\log Y/\log p\rfloor$. For $p\nmid A$ the cost
is therefore $O(p^{-2})$ by \eqref{eq:val}. At each fixed
prime it tends to zero, also after allowing for the fixed
division by $A$. Summation by dominated convergence gives
the required coupling. Above $Y$ use the first assertion and
the geometric laws for $\Prb_0$, including the two possible
orientations at a split prime. For \eqref{eq:locals} use
simple lifting except at $p\mid j$, where it suffices to
charge $1/p$. The box assertions follow directly from the
unrestricted valuations, also for the primes beyond $X$.
\end{proof}

\subsect{What the norm cutoff costs}
Put $T=\log\NN\rb/L$. Under $\Prb_0$,
\begin{equation}\label{eq:T}
 \Prb_0(T\le1)=\frac{\rho_F L+O_F(1)}{Z_X},
       \qquad
 \Prb_0(T\in I)\ll_F |I|+1/L
\end{equation}
for any interval $I$ in $[-1,2]$. In the equality every
ideal of norm at most $X$ is available. In the bound drop
the restriction on primes for an upper bound and apply
\eqref{eq:count} by partial summation, including the ideal
of norm one when necessary.
Under the coupling of Lemma~\ref{lem:local} the two totals
differ by $o(1)$ in probability. Hence \eqref{eq:T} holds
under $\Prb_m$ with an extra $o(1)$, by enlarging intervals
by a width tending sufficiently slowly to zero.

\subsect{Summing the marked prime}
In \eqref{eq:Bj} write $\ra=\rb\rp$ with $\rp$ the marked
prime. If $p=\NN\rp$ does not divide $D_j$, then
$\Sigma_j(\ra)=\Sigma_j(\rb)$ by \eqref{eq:sigma}.
We can use this equality in the sum at cost $o(1)$
even when allowing every mark. To see the cost on the
original side, the possible $p\mid D_j$ with $p>X^\kappa$
are prime divisors of $j$, bounded in number. For each,
by positivity, \eqref{eq:positive} and \eqref{eq:Pm},
\begin{equation}\label{eq:markbad}
 \frac1X\sum_{\substack{\NN\ra\le X\\p\mid\NN\ra}}\Sigma_j(\ra)
 \le\sum_{\substack{\NN\ra\le X\\p\mid\NN\ra}}
                 \frac{\Sigma_j(\ra)}{\NN\ra}
 \le\frac{Z_X}A\Prb_m(p\mid\NN\rb)\ll L/p .
\end{equation}
On the side using $\Sigma_j(\rb)$ the sum over $\rb$
has $\NN\rb\le X/p$. Thus its cost for each $p$ is also
$O(L/p)$ by \eqref{eq:Pm}, with at most two choices of $\rp$.
All the unmarked representations have summed weights at most
one for a fixed free interval. In the box there is no exception.

Fix an interval $i$ available for the mark. With
$T=\log\NN\rb/L$ the prime ideal theorem gives
\begin{align}
 &\sum_{\rp}^{(1)}
       \frac{\log\NN\rp}L\Phi_i\left(\frac{\log\NN\rp}L\right)
          T_j\left(\frac{\NN\rp\,\NN\rb}{N^2}\right)
   \notag\\
 &\hspace{25mm}=\frac{N^2}{L\NN\rb}
    \left(\Phi_i(1-T)\int C+o(1)\right).\label{eq:markpnt}
\end{align}
The superscript restricts to rational prime norms.
On the support of $T_j$ the position is $1-T+O(1/L)$.
If either main test occurs, the scale of $\NN\rp$ is at least
a constant times $X^\kappa$. Thus partial summation gives the
estimate uniformly, since the variations of the radial tests
are bounded. Prime ideals of degree two are negligible here.
We use \eqref{eq:density}. The summed error is $o(1)$ in
\eqref{eq:Bj} by \eqref{eq:Pm} and $Z_X\ll L$.

Let $W_*(\rb)$ be the sum of the unmarked weights of the
cofactor, including the list assignments, multiplied by
$\Phi_i(1-T)$ and summed over the possible free intervals $i$.
The completed configuration must satisfy the two occupancy
conditions in \eqref{eq:reserved}. Since the supports are
disjoint, $0\le W_*\le1$.
Let $f_*(\rb)$ be the test read from the completed profile,
including one extra unit in each count. This is well defined
when $W_*>0$ since the data used in the test do not depend on
the assignment between lists. The possible repeated prime
is still counted as if the two occurrences were distinct.
Give $f_*$ any bounded value elsewhere. We have proved
\begin{equation}\label{eq:expected}
   \sum_\iota f(\cA_\iota)\sB_j(U_\iota)
    =\frac{Z_X}{\rho_F L}\frac{\int C}A
       \EE_m[\ind_{T\le1} W_*(\rb)f_*(\rb)]+o(1).
\end{equation}
Here $\EE_m$ is expectation for $\Prb_m$. All errors are
uniform over the stated tests. In the unrestricted case
one may take any fixed smooth compactly supported radial
density, using its own integral in place of $\int C$.

\section{A Poisson count and a Poisson--Dirichlet list}\label{sec:law}

\subsect{Loss of mass in the product measure}
We first show that the parameters in Section~\ref{sec:profiles}
can be chosen so that
\begin{equation}\label{eq:defect}
                  \EE_m[\ind_{T\le1}(1-W_*)]\ll\epsilon_0+o(1).
\end{equation}
Use Lemma~\ref{lem:local} and Markov's inequality for the two
bounds on $\rh,\rh_0$, taking $C_*$ large.
For \eqref{eq:gcut} the second coordinate in \eqref{eq:localclass}
has valuation exactly $v_p(j)$ at $p\le Y$, since $D_j$ has
strictly higher valuation. For $p^u\mid g$ one needs also
$p^u$ dividing the first coordinate, of probability at most
$\min(1,p^{v_p(A)-u})$. Thus
\[
        \EE_m\log g\ll_A 1+\sum_{p\mid j}\frac{\log p}{p-1}
                              \ll_A \log\log(3M).
\]
Use Mertens up to $\log(3M)$ and $\sum_{p\mid j}\log p\le\log M$
beyond. In the box case $p^u\mid g$ has probability $p^{-2u}$
at $p\le Y$, giving a bounded expectation of $\log g$.
The cutoff therefore costs $O_A(1/C_*)$ in either case.

For $y<p\le Y$ the probability of valuation at least three
is $O(p^{-2})$ by \eqref{eq:val}. If $p\mid j$, divisibility
of the norm by $p$ forces $p\mid g$. If $p\nmid j$, for
large $N$ the roots of the norm in the first coordinate
are simple modulo $p$ and a square costs at most $2/p^2$.
In the unrestricted case a square has probability $O(p^{-2})$
by the geometric laws. Thus the new restrictions on valuations
above $y$ cost $o(1)$ in all.

Above $Y$ work
with the coupled variables under $\Prb_0$. Repetitions cost
$o(1)$. The number of factors above $(Y,X^\kappa]$ has mean
$\ell+O_{\kappa,B}(\log(2\ell))$ and variance $O(\ell)$ by
the geometric laws and Mertens' theorem. In fact the two
orientations at each split prime give the leading sum
$\sum_{Y<p\le X^\kappa,\,p\ {\rm split}}2/p$. Chebyshev's
inequality handles \eqref{eq:rcount}. The expectation of their
total log norm is $O(\kappa L)$. If this total is at most
$\nu L$ and there are no repeats, every assignment between
the two lists is admitted and the factors $2^{-r}$ sum to one.
The loss is $O(\kappa/\nu)+o(1)$.

The probability of having no factor of prime norm with position
in a fixed interval $[u,v]$ in $(0,1)$ is
\[
        \prod_{\substack{X^u\le p\le X^v\\p\ {\rm split}}}
                 (1-1/p)^2=u/v+o(1).
\]
Using just the cofactor for \eqref{eq:reserved} therefore
loses at most $400\lambda_1+4\lambda_2/\lambda_1+o(1)$.
A mark at $1-T\le\kappa$ on $T\le1$ costs $O(\kappa)+o(1)$
by \eqref{eq:T}.

For two large prime factors of the cofactor the probability
of occupying the same interval is bounded, apart from $o(1)$,
by the sum of the squares of the harmonic masses of the
intervals. This is $O_\kappa(\zeta)$ by Mertens' theorem and
independence. A collision with the mark and a prime $\rp$
at position $v$ requires
\[
       |1-2v-\log\NN(\rb/\rp)/L|\le\zeta .
\]
Under $\Prb_0$, on the event $\rp\mid\rb$, removing one copy
of $\rp$ restores the original distribution by the geometric
law. Thus \eqref{eq:T} gives a cost
$O((\zeta+1/L)/\NN\rp)$ per prime. Sum over the large primes.
The coupling to $\Prb_m$ changes $T$ by at most $\zeta$
apart from an event of probability $o(1)$, so an enlargement
by $\zeta$ suffices for all the collisions at once.
Finally shrink the strips used for smoothing. Their total
loss can be made arbitrarily small for fixed $\kappa$ and
fixed partition, using Mertens for the cofactor and
\eqref{eq:T} for the mark. These estimates prove
\eqref{eq:defect}, in the order of choices stated earlier.

\subsect{Removing dependence on the total}
Write $\cL(\rb)$ for the decreasing list with one entry
$\log p/L$ for each prime factor of $\NN\rb$, with repetitions.
Its sum is $T$. On $T\le1$ put
\[
             \cL^+(\rb)=
                 \sort\big(\cL(\rb)\sqcup\{1-T\}\big).
\]
On the support of $W_*$ away from repeats above $Y$, the
discrete observations read from the profile equal the two
counts of $\NN\rb/A$ increased by one, its small valuations and
$D(\NN\rb/A)$.
The ranked list can be replaced by $\cL^+$ with error
\eqref{eq:listcost}. In particular the mark at $1-T$
requires no further independent sampling. By
\eqref{eq:defect} we can use these new observations
everywhere on $T\le1$, deleting $W_*$ in \eqref{eq:expected}
with cost $O(\epsilon_0)+o(1)$. We take
$\nu,\zeta/\kappa<\epsilon_0$.

Put $Z=\exp(L/\ell^4)$ and remove from $\cL(\rb)$ all
entries above rational primes $p\le Z$, writing $T'$ for
the remaining sum. The removed mass tends to zero in
probability uniformly in $m$. This follows from
Lemma~\ref{lem:local} and the expectation $O(\log Z/L)$
under $\Prb_0$. Hence we may use the remaining list with
the entry $1-T'$ and the condition $T'\le1$ at cost $o(1)$,
by \eqref{eq:T}, boundedness and the Lipschitz condition.
The resulting list and the cutoff now use only primes $>Z$.

\subsect{The exact integer counts}
Except on an event of probability $o(1)$ the difference of the
counts, the identity and multiplicity of the repeated primes,
and the small valuations are supplied entirely by the range
$p\le Y$. With the coupling of Lemma~\ref{lem:local}
these data have the law of $E_m,D_m^*,\bV_m$ up to $o(1)$
in total variation. They may be taken from this range alone
by truncating $D_m^*$ there. In particular we need to randomize
only one count.

Above $(Y,Z]$ both counts agree with the same sum of independent
Bernoulli variables up to $o(1)$ in coupling probability under
$\Prb_0$, by taking the presence of each prime ideal over
a split $p$. Replace these indicators by independent Poisson
variables of the same means at cost
$O(\sum_{p>Y}p^{-2})$. The resulting law is
\begin{equation}\label{eq:pois}
     \Pois(\lambda_*),\qquad
     \lambda_*=\sum_{\substack{Y<p\le Z\\p\ {\rm split}}}2/p
                                  =\ell+O_B(\log(2\ell)).
\end{equation}
The same approximation holds under $\Prb_m$, by coupling
just this range. All three ranges are independent before
the remaining cutoff $T'\le1$.

The distinct prime count below $Y$ has expectation
$O_B(\log(2\ell))$ by Lemma~\ref{lem:local}, and above $Z$
the same bound holds under $\Prb_0$ by Mertens. Thus under
$\Prb_m$, including the extra unit from the mark, the
translation of the count in \eqref{eq:pois} is
$o(\sqrt\ell)$ in probability. Conditional on the two outer
ranges this translation is fixed. The sum of absolute
differences of the probabilities for a Poisson variable of
mean $\lambda_*$ and its translation by an integer $h$ is
$O(|h|/\sqrt\ell)$ by unimodality and Stirling's formula,
and is always at most two. The change of mean to $\ell$
costs $O(|\ell-\lambda_*|/\sqrt\ell)$ by adding a Poisson
variable to the smaller law and applying the translation
bound. Integrating over the outer ranges proves that we may
use $\Pi$ independent of both ranges, with the same addition
of $E_m$ to obtain the count with multiplicity.
This argument permits arbitrary tests of the exact counts,
even in the presence of the ranked list.

\subsect{The remaining list}
Under $\Prb_0$, $\cL(\rb)$ converges in law in $\ell^1$
to the decreasing list of points of a Poisson process $\Xi$
on $(0,1]$ of intensity $\dd v/v$. Indeed, above any fixed
positive threshold the sum of the error probabilities for
repeats and for inert primes tends to zero. At split primes
the two orientations are independent. Mertens' theorem and
the Bernoulli approximation therefore give independent
Poisson counts on each finite family of disjoint intervals
there, with the indicated means. Rounding to a fine partition
then gives convergence of the lists above the threshold.
Below a threshold $u$ the expected mass is $O(u)+o(1)$,
by summing $(\log p)/(pL)$ and the convergent contributions
of higher powers. This gives convergence in $\ell^1$,
including convergence of the total to $T_\infty=\sum_{v\in\Xi}v$.
Lemma~\ref{lem:local} gives the same limit for $\Prb_m$,
uniformly, also for the list using only $p>Z$.
By \eqref{eq:T}, $T_\infty$ has no atom at one and
$\Prb(T_\infty\le1)>0$.

For clarity we identify the law of the augmented list
directly. The scale invariant process is classical
\cite{ABT}. For $0<s\le1$ the absence of points above
$s$ has probability $s$. Conditional on this absence,
the points below $s$ divided by $s$ have the original law.
Thus on $T_\infty\le1$, the total is uniform on $[0,1]$
and the normalized list $\Xi/T_\infty$ is independent
of the total. Denote its conditional law by $\cD$.

Select a point of the process with probability equal to its
share of the total. For a bounded test $G$ of this normalized
point and the remaining list divided by the original total,
its expectation with the indicator $T_\infty\le1$ is
\begin{equation}\label{eq:palm}
     \int_0^1\EE\left[\ind_{T_\infty\le s}
               G(1-T_\infty/s,\Xi/s)\right]\frac{\dd s}s .
\end{equation}
Indeed, insert a point $u$ with intensity $\dd u/u$, weight
it by $u/(u+T_\infty)$ and put $s=u+T_\infty$. The insertion
identity follows by conditioning on the Poisson count above a
positive threshold and summing over the choice of the point
there. The process below that threshold is independent.
Let the threshold decrease to zero, using that the sum of
selection probabilities is at most one. By scaling, the
integrand before $\dd s/s$ is
$s\,\EE[\ind_{T_\infty\le1}G(1-T_\infty,\Xi)]$.
Reunite the selected point and the other points and sort.
This shows that
\[
        \sort(\Xi\sqcup\{1-T_\infty\})\mid T_\infty\le1
             \quad\text{has law }\cD,\qquad
        \cD=\cL_{\rm law}\big(\sort(\{1-U\}\sqcup U B')\big),
\]
where $U$ is uniform, $B'$ has law $\cD$, and they are
independent. Here $\cL_{\rm law}$ denotes distribution.
Iteration gives \eqref{eq:gem}, since the expected remaining
mass after $k$ steps is $2^{-k}$.

We conclude that given $T'\le1$ the augmented list converges
to $\bP$. This convergence is uniform on the bounded
$1$-Lipschitz tests, by the bounded Lipschitz characterization
of weak convergence on a separable metric space.
The preceding count comparison was in total variation
averaged over the outer ranges. After that comparison the
local variables are independent of this list and cutoff.
Finally $\Prb_m(T'\le1)=\rho_F L/Z_X+o(1)$ by \eqref{eq:T}.
This cancels the normalizing factor in \eqref{eq:expected}
and proves \eqref{eq:prob}.

\section{Returning to unweighted intervals}\label{sec:assemble}

We deduce Theorems~\ref{th:forms} and \ref{th:thin}
from the two transfer propositions.
Start with a fixed nonnegative smooth test $C$. On a line in
\eqref{eq:coord} every norm is divisible by $A$, and the same
holds in \eqref{eq:Bj} whenever $\Sigma_j(\ra)>0$.
Taking the test one in \eqref{eq:prob} gives
\[
  \frac1N\sum_{x\equiv t\bmod A} C(x/N)
              \big(1-W((x+\omega j))\big)
           \ll_C \epsilon_0+o(1)+\cR_j(C).
\]
Here we used the elementary count of the whole progression
and the fact that $A$ is supported below $Y$. By
\eqref{eq:unweight} and \eqref{eq:prob}, for every
$f\in\FF_y$ the absolute value of
\[
    \frac1N\sum_{x\equiv t\bmod A} C(x/N)
            f\big(\cA(\NN(x+\omega j)/A)\big)
                   -\frac{\int C}A\EE f(\cB_m)
\]
is bounded by the same expression up to a constant.
In particular, none of the positivity arguments imposed a
uniform bound on the loss of representations on every line
before summation of the analytic errors.

For an interval in $n$ pass to $x=an+r_0m$.
Round the endpoints in $x/N$ on a fixed grid of mesh $\gamma$
and smooth at that scale. Use zero for an empty rounded interval.
This gives a finite family of nonnegative smooth tests.
For the original unweighted sum the endpoint error is
$O_Q(\gamma+1/N)$ after normalization. The integral divided
by $A$ changes by $O_Q(\gamma)$ from $|I|/N$.
Given the accuracy in the theorems, choose $\gamma$ small,
then $\epsilon_0$ sufficiently small for this family.
The constants multiplying $\epsilon_0$ in \eqref{eq:prob}
are controlled by fixed norms of the tests, since each
loss in the probability argument was estimated after the
prime ideal theorem had been applied at fixed profiles.
More precisely, only $|\int C|$ multiplies the probability
errors after \eqref{eq:expected}. All the grid tests are
bounded by one with common compact support, and on each
line we use just one of these tests for the loss of mass.
Thus $\epsilon_0$ can be taken to be a sufficiently small
multiple of $\min(1,\eps)$ depending only on the form.
The cost $400\lambda_1$ in Section~\ref{sec:law} allows us
to take $\lambda_1$ a fixed small multiple of $\epsilon_0$,
then choose $\lambda_2,\nu,\kappa$ and the remaining parameters
to fit this accuracy. The smaller choices do not reduce
the allowed $\delta$ in \eqref{eq:cubic}. In particular
$\delta=\lambda_1/20$ gives the asserted dependence in
Theorem~\ref{th:forms}.

Let $S$ be the number of exceptional lines for this accuracy.
For large $N$ their total error forces a lower bound
$\gg_{\eps,Q}S$ for the sum of $\cR_j(C)$ over the indicated
ordinates and tests, splitting the lines also by $t\bmod A$.
The number of such classes is fixed.
Proposition~\ref{prop:uncond} gives $S\ll_D M L^{-D}$
after absorption of $o(S)$. In the other case,
Proposition~\ref{prop:cond} gives
\[
          S\ll\sqrt S\,M^{1/4}(\log(2M))^{1/8}
                      L^\alpha\exp(C'\sqrt\ell)
\]
when $M$ tends to infinity. Squaring after division by
$\sqrt S$ for $S>0$ proves \eqref{eq:thin}, since $M=s_0H$.
For bounded $M$ the conclusion is immediate. This reduces
both theorems to the estimates for the profiles.

\section{Periodic weights on the ordinates}\label{sec:period}

We start the proof of Proposition~\ref{prop:uncond}.
In Sections~\ref{sec:period}--\ref{sec:rebuild} assume
\begin{equation}\label{eq:cubic}
  M\ge N^{1/3-\delta},\qquad 0<\delta<\lambda_1/10,
               \qquad K=X^{1/3+\lambda_1/10}.
\end{equation}
Thus $M\ge N^{0.32}$ and $K/(N/M)$ exceeds a fixed positive
power of $X$. Write $U=U_\iota$ for one profile.
We first estimate a single frequency in a periodic line weight.
All the implied constants in this part may depend on the
profile parameters. Powers denoted by $C'$ or $C''$ can
change between occurrences.

For $h\bmod q$ reduced set
\begin{equation}\label{eq:G}
 G_{h,q}(u)=\frac{1}{\rho_F N^2}
       \sum_{\ra} U(\ra)T_{Mu}(\NN\ra/N^2)
          \frac1A\sum_{c\bmod A}\e(-ct/A)\Gamma_{q,h,c}(\ra).
\end{equation}
By \eqref{eq:positive}, \eqref{eq:g1} and the derivative
bound after \eqref{eq:density},
\begin{equation}\label{eq:Gnorm}
                |G_{h,q}(u)|+|G_{h,q}'(u)|
                     \ll C_1^{\omega(q)}/q^2 .
\end{equation}

\begin{prop}\label{prop:period}
Let $q\le L^{D_0}$ and let $G$ be smooth, supported in $[-2,2]$,
with each derivative of fixed order bounded by a fixed power
of $L$. For every fixed $D_1>0$,
\begin{align}
 &\sum_{x\equiv t\bmod A,\,j\in\Z}
   C(x/N)G(j/M)\e(hj/q)U((x+\omega j))\notag\\
 &\hspace{20mm}= NM\int G(u)G_{h,q}(u)\dd u
                                    +O(NM L^{-D_1}).\label{eq:period}
\end{align}
The exponent $D_0$ and all the derivative bounds are fixed
before $D_1$ is chosen.
\end{prop}

Expanding the class of $x$ gives $A$ phases as in
\eqref{eq:gamma}. Put $q_1=Aq$. Extract in each factor of
\eqref{eq:dec} the part supported above primes dividing $q_1$,
and let $\rd$ be the product of those parts, of norm $d$.
The remaining ideals are prime to $(q_1)$. The large primes
are automatically prime to $(q_1)$ for large $X$.
Section~\ref{sec:field} applies, with at most $q_1^2$
finite characters and coefficients of modulus at most one.
The principal extension has the factor
$\Gamma_{q,h,c}(\ra)$, since the ideals remaining after
extraction are locally units at $q_1$. Its integral is
exactly the one on the right of \eqref{eq:period} by
\eqref{eq:normal}.

\subsect{Two primes to keep intact}
In each of the ranges \eqref{eq:reserved} reserve the prime
in the first occupied interval. We allow either one to be the
marked prime. After subdivision into smooth dyadic ranges let
their lengths be $P_1,P_2$ in the order of \eqref{eq:reserved}.
A dyadic length means a scale comparable to each norm in
the support, with fixed comparison constants. The slack in
\eqref{eq:lengthdata} below absorbs these constants.
We will use the following estimate for the second prime, proved
in Appendix~\ref{sec:strip}. For a nonprincipal $\Psi$ as in
\eqref{eq:hecke}, $|\xi|\le X$, $q_1\le L^{C'}$, $|t'|\le L^{C'}$,
$X^c\le P_2\ll X$ with fixed $c>0$, and any $D_2>0$,
\begin{equation}\label{eq:saved}
  \sum_{\substack{\rp\\(\rp,(q_1))=1}}^{(1)}
       \Psi(\rp)(\NN\rp)^{-it'} V(\NN\rp/P_2)
                      \ll_{D_2} P_2 L^{-D_2}.
\end{equation}
Here $V$ is smooth on a fixed compact subinterval of $(0,\infty)$
with derivative bounds of the kind allowed for $G$.
This will absorb every fixed power of $L$, provided that
the sum in angle over all the other factors costs at most
such a power after normalization by length. The role of $P_1$
is to make this last estimate possible.

\subsect{Large extractions and prime powers}
We give two reductions for both the original sum and its
principal part before estimating the difference.
Every product in our calculation has at most a fixed power
of the ideal divisor function $\ttau$ times a power of $L$
as total absolute weight. Indeed the number of ordered
factorizations into a fixed number $k$ of ideals is the
$k$-fold divisor function $\tau_{F,k}$, and the number of
large factors is bounded in terms of $\kappa$.
On norms $\ll X$ these bounds are $X^{o(1)}$.
For any ideal of norm $d\ll X$, the number of its points
in the indicated rectangle is
\begin{equation}\label{eq:rect}
        O_F(NM/d+N/\sqrt d+1)=O_F(NM/d+N/\sqrt d).
\end{equation}
Distinct points are separated by $\gg_F\sqrt d$ in
the two coordinates, since the absolute norm of their
difference is at least $d$.
We may discard $d>X^{\lambda_1/10}$ in the extraction
above. In fact, for fixed $k$,
\[
   \sum_{\rd\ \mathrm{above}\ q_1}
        \frac{\ttau(\rd)^k}{\sqrt{\NN\rd}}
                   \ll \prod_{p\mid q_1}(1+C_k/\sqrt p)=X^{o(1)} .
\]
The term $NM/d$ saves a power by keeping half the exponent
of $d$, and $N/\sqrt d$ saves a power by \eqref{eq:cubic}.
For the integral term use $|\Gamma|\le1$ and the ideal
multiple count $O_F(X/d)$. When $d$ is retained its cost
with denominator $d$ is at most a fixed power of $L$.

In the other large prime factors, those apart from $P_1,P_2$,
we can replace the indicator of prime ideals of rational
prime norm by $\Lambda_F(\rn)/\log\NN\rn$, where $\Lambda_F$
is the ideal von Mangoldt function. The extra terms are
divisible by an ideal of norm $p^v\ge X^\kappa$ with $v\ge2$,
including the primes of degree two. By \eqref{eq:rect} they cost
\[
 X^{o(1)}\left(
       NM\sum_{p^v\ge X^\kappa,\,v\ge2}p^{-v}
                +N\sum_{p^v\ll X,\,v\ge2}p^{-v/2}\right)
                 \ll X^{o(1)}(NM X^{-\kappa/4}+NL).
\]
For the first sum use $p^{-v}\le X^{-\kappa/4}p^{-3v/4}$.
Only the first term is needed in the integral estimate.
Hence the two reductions for the difference lose a power
even after any fixed logarithmic factors.

\subsect{Further factorization}
On each dyadic range of a replaced variable with upper norm
bound $R_0$, take $\mu_0$ to be $\mu_F$ cut off at
$R_0^{1/20}$, and $\mathbf{1}$ the constant function on
ideals. With $*$ denoting ideal convolution and $\log\NN$
the log norm function, use the Heath-Brown identity \cite{HBid}
in the form
\begin{equation}\label{eq:hb}
       \Lambda_F=\sum_{i=1}^{20}(-1)^{i-1}\binom{20}{i}
          \mu_0^{*i}*\mathbf{1}^{*(i-1)}*(\log\NN)
                           \qquad(\NN\rn\le R_0).
\end{equation}
Indeed, convolve $\Lambda_F$ with
$\delta_1-(\delta_1-\mu_0*\mathbf{1})^{*20}$, where $\delta_1$
is the convolution identity. The twentieth power vanishes
on this range and $\mathbf{1}*\Lambda_F=\log\NN$.

Subdivide the new variables into smooth dyadic ranges, retaining
the truncation on each $\mu_0$. Separate the tests of the
products in \eqref{eq:hb} by Mellin inversion on the imaginary
axis. The factors $\log\NN\rp_{i_*}/L$ and the reciprocal
logarithms are included in the smooth tests of the original
products. Split $r$ in \eqref{eq:rcount} between the two
lists, imposing all the resulting individual conditions
on their coefficients. The small ideal and each list are
single variables of length $\ll X^{1/10}$ after extraction.
All variables other than the two reserved primes that do
not have smooth weights are of length $\ll X^{1/10}$,
by \eqref{eq:hb}. We keep the restriction of coprimality
to $(q_1)$ on the remaining variables, also on the smooth
ones. The number of choices of ranges and of count splittings
is $O(L^{C'})$. Only retain boxes for which the product of
all lengths times $d$ is comparable with $X$.
The cutoffs on products can be placed inside these boxes
before Mellin inversion. This last convention avoids any
summation over incompatible lengths after separation.

\section{How to obtain two long groups}\label{sec:lengths}

The next observation applies to every retained box, before
any averaging. Set aside $P_2$ and let $U_0$ be the product
of the other lengths, omitting the fixed extraction $d$.
By \eqref{eq:reserved} and the restriction on $d$ we have,
for large $X$,
\begin{equation}\label{eq:lengthdata}
     U_0\ge X^{1-1.2\lambda_1},\qquad
                  X^{3.9\lambda_1}\le P_1\le X^{0.011}.
\end{equation}

\begin{lem}\label{lem:lengths}
The variables of product length $U_0$ can be put in two
groups of lengths at least $K$ each, or there is a single
smooth variable of length $P>U_0/K$.
\end{lem}

\begin{proof}
A length in $[K,U_0/K]$ gives the two groups directly.
A larger variable is smooth, by Section~\ref{sec:period}.
Otherwise all variables are shorter than $K$. In any
order multiply the lengths other than $P_1$ until the
product first reaches $K$. This is possible by
\eqref{eq:lengthdata}. If it exceeds $U_0/K$, the product
$V$ just before the crossing satisfies
\[
           K>V>U_0/K^2,\qquad K^3/U_0\le X^{1.5\lambda_1}.
\]
Thus $VP_1>K$ and $VP_1<K X^{0.011}<U_0/K$.
Using $P_1$ in place of the last variable gives the two
groups in this case too.
\end{proof}

For the periodic term the length condition has a simple
interpretation. Write a group of length $R$ in the form
\[
       B_R(\Psi)=\frac1R\sum_{\NN\rn\asymp R}
                       b(\rn)\Psi(\rn)
\]
where the coefficients vanish on ideals sharing a factor
with $(q_1)$. They may contain any separated imaginary
powers, but are independent of $\Psi$. The factorization
above implies $|b(\rn)|\ll L^{C'}\ttau(\rn)^{C'}$ for a
fixed $C'$. For bounds on their squares we can use
\begin{equation}\label{eq:divisor}
 \sum_{\NN\rn\le R}\ttau(\rn)^k\ll R L^{C_k},\qquad
 \sum_{g\le R}\ttau((g))^k\ll R L^{C_k}
                    \quad(1\le R\ll X)
\end{equation}
for each fixed $k$. Multiply the harmonic sums by $R$
and use Euler products, with $\ttau((g))\le\tau(g)^2$.

\begin{lem}\label{lem:angle}
For a fixed finite character $\chi$ and $J\ge1$ we have
\begin{equation}\label{eq:angle}
      \sum_{\substack{|\xi|\le J\\\text{admissible}}}
             \sum_{\Psi\text{ extending }\eqref{eq:hecke}}
                |B_R(\Psi)|^2
                       \ll L^{C''}(1+J/R) .
\end{equation}
The exponent is independent of the bound on $q_1$
when the coefficient bound is.
\end{lem}

\begin{proof}
Call an ideal primitive if it has no divisor $(g)$ for
an integer $g>1$. Write $\rn=(g)\rb$ with $\rb$ primitive.
The content $g$ is uniquely determined by the lattice of
$\rn$ in $\OO$. In each class use the representative
$\rB$ of Section~\ref{sec:field} and represent $\rB\rb$
by a generator $z$ with angle in the chosen period.
Its coordinates in a basis of $\rB$ are relatively prime,
since $z\in d\rB$ implies $(d)\mid\rb$ for $d\in\Z_{>0}$.
For $g\asymp G$ the lengths of these coordinate vectors
are $O_F(\sqrt R/G)$. Two different vectors have nonzero
integer determinant. Indeed equal rays give identical
primitive vectors, and opposite directions are excluded
by the choice of period or positivity. The modulus of the
determinant is $O_F((R/G^2)|\theta-\theta'|)$, using the
sine or the hyperbolic sine on a compact interval.
Split the period in two halves so that reduced distances
are ordinary distances in each. The spacing in $\theta/P$
is then $\gg_F G^2/R$.

The character on $(g)$ equals $\chi(g)$ for every extension.
On the chosen class the remaining dependence is, up to a
common phase, a coefficient of modulus one depending on
$\chi,z$ times $e^{i\xi\theta(z)}$, by the local generator
argument of Section~\ref{sec:field} applied to $\rB$.
For each $\rb$ group first over $g\asymp G$.
By Cauchy--Schwarz and \eqref{eq:divisor}, the sum of squares
of the grouped coefficients before division by $R$ is
\[
 \ll L^{C''}G\sum_{g\asymp G}
     \ttau((g))^{2C'}\!\!\sum_{\NN\rb\ll R/G^2}
                      \ttau(\rb)^{2C'}
 \ll L^{C'''}R .
\]
The additive large sieve \cite{MV}, in the progression of
frequencies of step $2\pi/P$, costs $O_F(J+R/G^2)$.
The number of extensions at each frequency is $h_F$.
Sum the $O(L)$ dyadic ranges by Cauchy--Schwarz and divide
by $R^2$ to obtain \eqref{eq:angle}.
\end{proof}

For two groups of length at least $K$ this proves
\begin{equation}\label{eq:pairangle}
       \sum_{|\xi|\le K}^{\rm adm}\ \sum_\Psi
                |B_R(\Psi)B_{U_0/R}(\Psi)|\ll L^{C'}
\end{equation}
by Cauchy--Schwarz, uniformly in the heights of the imaginary
powers. We next show why the smooth alternative is sufficient
as well.

\section{A long smooth factor and the angular integral}\label{sec:smooth}

Suppose that $P>U_0/K$ is as in Lemma~\ref{lem:lengths}.
Let $t'$ be the total Mellin height on this variable.
Then, for $|\xi|>C_F(1+|t'|)$ with a sufficiently large
constant, its normalized sum satisfies for any fixed $D>2$
\begin{equation}\label{eq:poissonsmooth}
       |B_P(\Psi)|\ll_D L^{C'}
            \left(\frac{|\xi|}{P}+(1+|\xi|)^{-D}\right).
\end{equation}
The exponent may now depend on the bound for $q_1$.
To prove this, use generators in each class as before,
with a smooth partition in angle whose translates by the
unit period sum to one. In the complex case one may use
all generators with equal weight divided by the number of
units. The factor involving the finite character and the
restriction to ideals prime to $(q_1)$ is constant on
residue classes of the lattice $\rB$ modulo $q_1\rB$,
after the angular factor is separated. This follows by
taking ratios of the generators even when $\rB$ is not
prime to $(q_1)$.

Apply Poisson summation on each residue class, scaling the
two real variables by $\sqrt P$. On a fixed compact set
away from the origin, and away from the axes in real
signature, the phase before the dual linear form is
\[
                      \xi\theta-t'\log\NN z .
\]
In the complex case $\theta$ is locally the imaginary
part of the holomorphic logarithm. Its real Hessian has
determinant $-|z|^{-4}$ in orthonormal coordinates.
In the real case the coefficients of the two logarithms
are $\xi/2-t'$ and $-\xi/2-t'$. Consequently the Hessian
divided by $|\xi|$ is uniformly nonsingular in either case.
The gradient before adding the linear form is also
$\gg_F|\xi|$. Stationary phase in two variables, on a
fixed finite partition, gives $O(L^{C'}/|\xi|)$ per integral
of dual frequency $\ll_F|\xi|$, with rapid decay at zero
by integration by parts. Here and below we use the uniform
form of stationary phase on compact sets, as in
\cite[Theorem 7.7.5]{Horm}. A finite cover by sets of
invertible gradient map gives uniformity under bounded
linear perturbations, using integration by parts where
the gradient is bounded below.

The nonzero dual frequencies in this range number
$O_F(q_1^2|\xi|^2/P)$, since their spacing and distance
from zero are $\gg_F\sqrt P/q_1$. For larger frequencies
with a large enough implied constant the gradient of the
full phase is comparable with their length. Repeated
integration by parts gives rapid decay, whose sum is
$O_D(L^{C'}(1+|\xi|)^{-D})$ by increasing the order.
The covolume factors after normalization and summation
over the $O(q_1^2)$ classes are bounded. This proves
\eqref{eq:poissonsmooth}.

In the analogue of \eqref{eq:pairangle} with lengths
$P,U_0/P$, estimate the complement by \eqref{eq:angle}.
For the first term of \eqref{eq:poissonsmooth} the cost,
up to powers of $L$, is
\[
      \frac{K^{3/2}}{P}\left(1+\frac{KP}{U_0}\right)^{1/2}
          \ll\frac{K^3}{U_0^{3/2}}\ll X^{-1/10}.
\]
Indeed $KP/U_0>1$ and \eqref{eq:lengthdata} applies.
The rapidly decaying term is summable using the trivial
bound on the complement, and the low frequencies cost
$O(L^{C'}(1+|t'|))$ trivially. We have therefore proved
\eqref{eq:pairangle} in both cases with a possible
additional factor $1+|t'|$.

\subsect{Completing the periodic estimate}
Let $K_1=N/M$. Put $u=\log(R/N^2)$ and $s=K_1\theta$
on the support of $C(x/N)G(y'/M)$. The angle is taken near
zero. Both new variables range over a fixed compact set
and all fixed order derivatives of the test in these
coordinates are bounded by powers of $L$.
The transform in \eqref{eq:angular} followed by Fourier
inversion in $u$ therefore has bound
\begin{equation}\label{eq:basictrans}
  \ll_D K_1^{-1} L^{C_D}
                 (1+|\xi|/K_1+|\tau|)^{-D}
\end{equation}
at radial height $\tau$. Here inversion is on the line of
real part zero. The same transform with a fixed exponential
in $u$ will be used later on the critical line.

For a fixed extraction $\rd$ and a fixed box the total scale
from the lengths is $\ll X/d$. The transform contributes
$K_1^{-1}$, so the resulting scale is $O(NM/d)$.
All twists in the remaining factors have modulus one.
Truncate first at $|\xi|\le K$ by \eqref{eq:basictrans},
using the trivial bounds for the normalized sums, since
$K/K_1$ exceeds a positive power. The other Mellin
inversions come from smooth tests of products. For each
fixed order they have rapid decay in their own variables
at the cost of powers of $L$. In the range $|\xi|\le K$
we have an integrated tail estimate without paying $K$.
Use the two versions of \eqref{eq:pairangle}, and for
$P_2$ use the trivial bound. The cost before the decaying
factors is at most a fixed power of $L$ times one plus
the sum of the absolute heights. Fix an order of decay
larger than the number of heights plus four. We can
therefore truncate all heights at $L^{C''}$ with any
desired logarithmic saving by taking $C''$ sufficiently
large. The derivative losses at this order are independent
of $C''$.

On the remaining ranges every nonprincipal extension
has the saving \eqref{eq:saved} on $P_2$. The total loss
in the other factors, the inversions, the finite characters,
the boxes and the harmonic sum over extractions is bounded
by a fixed power of $L$, independently of the exponent in
\eqref{eq:saved}. Taking that exponent large proves
Proposition~\ref{prop:period}.

\section{The remainder on each family of lines}\label{sec:residual}

We now have to allow an arbitrary coefficient $|u_j|\le1$
on $1\le j\le M$. Keep the same profile $U$. Let
$T_0=L^{D_0}$ and divide the ordinates into
$V_0=\lceil T_0^6\rceil$ intervals of comparable length.
On each interval let $p_j$ be the orthogonal projection of
$u_j$ onto the span of $\e(hj/q)$ for distinct reduced
fractions modulo one of denominator $q\le T_0$, including
zero. Write $b_j=u_j-p_j$ and extend by zero off $[1,M]$.
As in \cite[Lemma 10.1]{PoulyLines}, we have
\begin{align}
  &p_j=\sum_{q\le T_0}\st_{h\bmod q}c_{h,q}\e(hj/q),
        \quad c_{h,q}\ll1,\quad
          \norm{p}_\infty+\norm{b}_\infty\ll T_0^2,\label{eq:proj}\\
  &\sum_j|b_j|^2\le M,\qquad
       \abs{\sum_j b_j\e(hj/d+v j/M)}\ll M |v|/V_0
                                      \quad(d\le T_0).\label{eq:b}
\end{align}
The coefficients $c_{h,q}$ are chosen separately on each
block. For the normalized inner product the Gram matrix has
diagonal one and absolute row sums off the diagonal
$O(T_0^4 V_0/M)=o(1)$ by spacing. This gives
\eqref{eq:proj}. In \eqref{eq:b} subtract the value of the
modulation at a block endpoint by orthogonality and use
Cauchy--Schwarz.

\begin{prop}\label{prop:res}
For each $D_1>0$, if $D_0$ is sufficiently large, then
\begin{equation}\label{eq:res}
     \sum_{j\le M} b_j\sum_{x\equiv t\bmod A}
                     C(x/N)U((x+\omega j))\ll_{D_1}NM L^{-D_1}.
\end{equation}
\end{prop}

Use the decomposition of Section~\ref{sec:period}, with
no extraction at a modulus. The replacement of the prime
indicators costs a power saving even with the bound $T_0^2$
on $b$. Use Lemma~\ref{lem:lengths} with $d=1$.
Restore $P_2$ on either side in the two-group case and
on the complementary side if there is a long smooth variable.
All estimates for the coefficients of grouped variables and
the integrals of the Mellin transforms with any fixed moment
are now by powers of $L$ independent of $D_0$.

\subsect{Two restrictions made before choosing the projection size}
We give the necessary extension of the divisor argument of
\cite[Section 15]{PoulyLines}. For any fixed positive integers
$k,l$ and $1\le j\le M$,
\begin{equation}\label{eq:oneline}
    \sum_{|x|\ll N}\tau_{F,k}((x+\omega j))^l
                                      \ll_{k,l} N L^{C_{k,l}} .
\end{equation}
There are boundedly many prime ideal factors of norm $>N^{1/8}$
with multiplicity. For the remaining factors form groups
until their norm first exceeds $N^{1/8}$ and repeat, keeping
the last group too. Each norm is at most $N^{1/4}$, and there
are boundedly many groups. By submultiplicativity and taking
the largest value among them, the summand is bounded by a
constant times
\[
       \sum_{\substack{\rd\mid(x+\omega j)\\\NN\rd\le N^{1/4}}}
                                        \ttau(\rd)^{C'} .
\]
Write $\rd=(g)\rd'$ with $\rd'$ primitive. In this section
$g$ denotes the content of the ideal in the current group.
It can differ from the content in the profile. The second
coordinates of $\rd$ are exactly $g\Z$. Indeed the gcd of all second
coordinates also divides all first coordinates, by
multiplication by $\omega$. At a fixed admissible second
coordinate the step in the first is $\NN\rd/g=g\NN\rd'$,
by the index. More explicitly
\begin{equation}\label{eq:lineclass}
     x+\omega j\in\rd\quad\Longleftrightarrow\quad
      g\mid x,j,\quad x/g\equiv u_{\rd'}j/g\bmod \NN\rd'
\end{equation}
for a fixed $u_{\rd'}$, using a vector of second coordinate
one in $\rd'$. The number of $x$ is $O(N/(g\NN\rd'))$
for these small ideals. The harmonic versions of
\eqref{eq:divisor} prove \eqref{eq:oneline}.

Truncate the two grouped coefficients at $L^E$, except that
a single long smooth variable is kept free. A violation
implies $L^{C'-E}\ttau((x+\omega j))^{C'}\gg1$.
The total weight of the factorizations of a point apart
from $b_j$ is again bounded by powers of $L$ and the divisor
function. Insert the preceding bound, then use
\eqref{eq:oneline} and Cauchy--Schwarz with
$\sum_{|x|\ll N,\,j\le M}|b_j|^2\ll NM$. We can also
restrict the content $g$ of the shorter group, or of the
cofactor of the free variable, to $g\le L^{E'}$.
Otherwise $g\mid x,j$, so $g\le M$, and the number of such
points is $O(NM L^{-E'})$ by summing $1/g^2$. Apply
H\"older with exponents $2,4,4$ to $b_j$, the divisor
bound and the indicator of these points. Both restrictions
therefore cost $O(NM L^{-D_1})$ in total for $E,E'$ large
enough, chosen before $D_0$. All restrictions are made with
the absolute coefficient bounds, independently of the phases.

\subsect{A long smooth variable}
Here the complementary ideal $\rd=(g)\rd'$ has norm
$\ll X^{1/3+1.4\lambda_1}\le N^{0.71}$ by
\eqref{eq:lengthdata}. Every multiple $x+\omega j$ gives
one ideal quotient. Its test depends smoothly on $x/N,j/M$,
with bounds on derivatives by powers of $L$ and of one
plus the absolute Mellin heights. Indeed the argument
of the smooth dyadic cutoff is
$\NN(x+\omega j)/(\NN\rd\,P)$ with $\NN\rd\,P\asymp N^2$.
Combining \eqref{eq:lineclass} with $x\equiv t\bmod A$
gives a progression of step $[g\NN\rd',A]$, if compatible.
Here brackets denote least common multiple. Compatibility
depends only on $j\bmod Ag$.

Replace the sum over that progression by its integral
divided by the step. The error by total variation is
$O(L^{C'})$ per cofactor and ordinate after the Mellin
integrations and coefficient bounds. The total is
$O(MT_0^2 N^{0.71}L^{C'})$.
In the integral keep the compatibility indicator and
subtract the smooth factor at an endpoint of each block.
The subtracted term vanishes by orthogonality since
$Ag\le T_0$ for large $D_0$. By \eqref{eq:b} and the
derivative bound the remaining cost is
\[
      \ll NM L^{C'}V_0^{-1}
           \sum_{\NN\rd\le N^{0.71}}\frac1{g\NN\rd'}
                    \ll NM L^{C'+2}V_0^{-1}.
\]
This proves the required estimate in the smooth case.

\subsect{The pairing for two arbitrary groups}
Let $R$ be the shorter length, so $K\ll R\ll N$.
For its ideal $\rd$ take the fixed inverse representative
$\rB$ of its class. At a fixed factorization of $(z)$,
write uniquely
\begin{equation}\label{eq:vw}
       z=vw,\quad v\in\rB,\quad w\in\rB^{-1},\qquad
       \rd=(v)\rB^{-1},\quad (z)/\rd=(w)\rB ,
\end{equation}
choosing $v$ in a half-open angle period and using the
positive quadrant in real signature. The angle of $w$
is then bounded in that signature. Conversely these pairs
recover precisely the factorizations after imposing the
test and ordinate conditions. One can first enlarge the
individual angular supports to fixed compact sets containing
all necessary angles for $w$.

The pairing $[vw]_2$ is perfect between the two lattices
in \eqref{eq:vw}. If $[vw]_2$ is integral for every
$v\in\rB$, then so is $[\omega vw]_2$, hence $vw\in\OO$
for every $v\in\rB$. Thus the dual is exactly $\rB^{-1}$.
Choose a basis in $\rB$ and the reversed dual basis in
$\rB^{-1}$. In these coordinates
\begin{equation}\label{eq:pairing}
       [vw]_2=v_1w_2+v_2w_1,\qquad
      |(v_1,v_2)|\asymp\sqrt R,\quad
                   |(w_1,w_2)|\asymp N/\sqrt R .
\end{equation}
For instance in the standard basis of $\Z[\sqrt{-5}]$ the
formula for the second coordinate is already of this form.
Here it holds also in a nonprincipal ideal class.
The content of $\rd$ is $(v_1,v_2)$ in the sense of gcd.
The first coordinate is an integral bilinear form, so
$[vw]_1\equiv t\bmod A$ separates by splitting the individual
vectors into classes modulo $A$. The function
$C([vw]_1/N)$ separates by Fourier inversion in the four
normalized vector coordinates, inserting fixed smooth
cutoffs on the two annuli. Its integrated Fourier cost is
bounded.

\subsect{The bilinear input}
For clarity we state the estimate we use from
\cite[Proposition 10.2]{PoulyLines}. Let $1\le R\le N$,
$\mathcal Q$ a fixed positive power of $\log(2N)$, and
$\mathcal Q^{10}\le M\le N$. Suppose $b$ supported on
$[1,M]$ satisfies
\begin{equation}\label{eq:bilhyp}
 \sum|b_j|^2\le M,\quad |b_j|\ll\mathcal Q^3,\quad
 \abs{\sum b_j\e(hj/d+vj/M)}\ll M\mathcal Q^{-3}
                  \quad(d\le\mathcal Q,\ |v|\le\mathcal Q^2).
\end{equation}
For coefficients of modulus at most one supported on the
annuli in \eqref{eq:pairing}, with the first vector primitive,
the estimate is
\begin{equation}\label{eq:bil}
 \abs{\sum_{v,w\in\Z^2}\alpha_v\gamma_w b_{v_1w_2+v_2w_1}}^2
       \ll (NM)^2\left(\frac{N}{RM}+L^{C_2}\mathcal Q^{-1/32}\right).
\end{equation}
Here $C_2$ is absolute, independent of the logarithmic power
defining $\mathcal Q$. This is precisely the imaginary part
of the product of the Gaussian integers with those coordinates.
Their Euclidean lengths are the lengths in \eqref{eq:pairing}.
This identification is only a change of variables in a sum.
No relation between the two ideal class groups is needed.

For $g\le L^{E'}$ divide the first vector by $g$ and set
\[
     N'=N/g,\quad M'=M/g,\quad R'=R/g^2,\qquad
             b'_j=b_{gj}/g,\qquad \mathcal Q=(\log(2N'))^{3D_0/4}.
\]
Changing $R'$ by a bounded factor if necessary gives
$1\le R'\le N'$. Take $D_0>4E'+10$, so that
$g\mathcal Q\le T_0$. The norm and supremum conditions of
\eqref{eq:bilhyp} follow from \eqref{eq:proj}--\eqref{eq:b}.
For the remaining condition insert the additive average
detecting $g\mid j$ and use \eqref{eq:b} at denominator
at most $gd$. This costs $O(M'|v|/V_0)$,
and $\mathcal Q^2/V_0\le\mathcal Q^{-3}$, since
$\mathcal Q\le T_0^{3/4}$ for large $N$.
Also $M'\ge\mathcal Q^{10}$ by \eqref{eq:cubic}. The logarithms
on the new scales are comparable with $L$.

Apply \eqref{eq:bil} and restore the factor $g$ for $b_{gj}$.
Since $gN'M'=NM/g$, the total cost relative to $NM$ is at most
\[
       \ll L^{C'}\sum_{g\le L^{E'}}\frac1g
                  \left(\frac{g^2N}{RM}
                         +L^{C_2}\mathcal Q^{-1/32}\right)^{1/2}.
\]
Here $C'$ includes the truncations, boxes and the integrated
norms and is independent of $D_0$. The first term saves a
power by \eqref{eq:cubic}. Taking $D_0$ large handles the
second term, proving Proposition~\ref{prop:res}.

\section{Recovering the full line density}\label{sec:rebuild}
We finish Proposition~\ref{prop:uncond}.
For a single profile put
\[
           M_j(U)=\sum_{q\le T_0}\st_{h\bmod q}
                                 \e(-hj/q)G_{h,q}(j/M).
\]
We claim for every $D_1>0$, with $D_0$ sufficiently large, that
\begin{equation}\label{eq:reconstruct}
          \sum_{j\le M}|\sA_j(U)-M_j(U)|\ll M L^{-D_1}.
\end{equation}
Test the difference against any $|u_j|\le1$ and use the
projection of Section~\ref{sec:residual}. The contribution
of $b_j$ to the first sum is admissible by
Proposition~\ref{prop:res} after division by $N$.
In the second sum subtract the value of $G_{h,q}$ at each
block endpoint using orthogonality. By \eqref{eq:Gnorm}
and $\sum|b_j|\le M$ this costs $O(M T_0^2/V_0)$.

On each block $MI$ and for each term $c_{h,q}\e(hj/q)$
of the projection, Proposition~\ref{prop:period} gives for
the first sum the main term
\begin{equation}\label{eq:blockmain}
                 c_{h,q} M\int_I G_{h,q}(u)\dd u .
\end{equation}
Indeed smooth the endpoints of $I$ at width $L^{-D_2}$
in $u$. The change before and after the periodic estimate
is $O(1+M L^{-D_2})$ per component by $U\le1$ and
\eqref{eq:Gnorm}. First choose $D_2$ large depending on
$D_0,D_1$, then use the periodic estimate with sufficient
precision for all the components, whose number is at most
$O(V_0 T_0^2)$.

In the second sum the matching fraction gives \eqref{eq:blockmain}
up to $O(1)$ by a Riemann sum. The cost for each distinct pair
of fractions is $O(T_0^2)$ by partial summation using
\eqref{eq:Gnorm} and their spacing. Thus the total additional
cost is polynomial in $L$, which is negligible since
$M\ge N^{0.32}$. This proves \eqref{eq:reconstruct} by duality.

Sum \eqref{eq:reconstruct} over the profiles with $D_1$
large in terms of $D$ and \eqref{eq:profiles}. To pass from
$M_j(U)$ to $\sB_j(U)$ use \eqref{eq:tails}. At this step
there is no loss from the number of profiles. In fact the
sum over the numerators at a given denominator can be
taken before multiplying by $U(\ra)$, and
$\sum_\iota U_\iota(\ra)\le1$ on the support of $T_j$.
Thus the first term of \eqref{eq:tails} contributes $o(S)$
on any $S$ ordinates. The second contributes
$O(MT_0^{-1/2})$ by \eqref{eq:tailmean}.
Enlarging $D_0$ if necessary gives \eqref{eq:uncond}.

\section{A large sieve at fixed restriction to rational integers}
\label{sec:scalar}
We turn to Proposition~\ref{prop:cond}. The modulus will now
grow with $M$. When $M$ is of order $N$ even the angular
range can have bounded length. We shall exploit the separation
of directions forced by a finite character average, and
keep the character on rational integers fixed in that average.

Let $\rf\mid(q_1)$. Write $l$ for the largest positive integer
such that $(l)\mid\rf$ and $m_0$ for the smallest positive
integer in $\rf$. Then
\begin{equation}\label{eq:smith}
        l\mid m_0\mid q_1,\qquad \NN\rf=l m_0 .
\end{equation}
Indeed, for the lattice $\rf$ in $\OO$ the first Smith
invariant is the gcd of the entries of a basis matrix.
The second is the exponent of the quotient, equal to $m_0$
since annihilating the class of one annihilates the ring.
The image of $(\Z/q_1)^\times$ in $G_{\rf}$ identifies with
$(\Z/m_0)^\times$. The unit group $G_{q_1}$ maps onto $G_{\rf}$.
For a character $\rho$ of $(\Z/m_0)^\times$ let $\cX_\rho$
be all the characters of $G_{\rf}$ restricting to $\rho$.
We lift them to $G_{q_1}$. In particular
\begin{equation}\label{eq:Xsize}
                     |\cX_\rho|=\vp_F(\rf)/\vp(m_0).
\end{equation}
This includes $\rf=\OO$, with $l=m_0=1$.

\begin{lem}\label{lem:scalar}
Let $a(\rn)$ be supported on primitive ideals of norm at most
$Z_1$ prime to $(q_1)$. For $J\ge1$ we have
\begin{equation}\label{eq:scalar}
 \frac1{|\cX_\rho|}\sum_{\chi\in\cX_\rho}
   \sum_{|\xi|\le J}^{\rm adm}\ \sum_\Psi
       \abs{\sum_{\rn}a(\rn)\Psi(\rn)}^2
             \ll_F (J+Z_1/l)\sum_{\rn}|a(\rn)|^2 .
\end{equation}
The innermost character sum outside the square runs over
the $h_F$ extensions of \eqref{eq:hecke}.
\end{lem}

\begin{proof}
Separate the classes at bounded cost and use
$\rB\rn=(z)$ as in Lemma~\ref{lem:angle}, taking the angle
in one period. Write $v_z\in G_{\rf}$ for the coordinate
of $z$ on a generator of $\rB/\rf\rB$. Then
$\Psi(\rn)$ is, up to a common phase, equal to
$\chi(v_z)e^{i\xi\theta(z)}$. There is no coprimality
condition on the chosen $\rB$.

Write $\xi=2\pi k/P+\xi_\chi$ with $0\le\xi_\chi<2\pi/P$.
The shift need not be common to the characters. Enlarge
the integer range to $|k|\ll_F 1+J$ and, for each $k$,
bound the square at the shift by the integral of the squares
of the sum and its first derivative in the shift over
$[0,2\pi/P]$, times a fixed constant. This is the elementary
one-dimensional Sobolev inequality. The derivative only
inserts $i\theta(z)$, which is bounded on the period.
Now at each fixed shift the coefficients are independent
of $\chi$.

Average over $\cX_\rho$ by orthogonality. This groups the
$z$ into classes in which $v_z/v_{z'}$ is a rational unit
modulo $\rf$. Inside such a group the character on ratios
is fixed by $\rho$, which just changes coefficient phases.
There is an integer $c$ with
$z-cz'\in\rf\rB\subset l\rB$, so the determinant of their
two coordinate vectors in the basis of $\rB$ is a multiple
of $l$. The primitivity argument of Lemma~\ref{lem:angle}
excludes determinant zero for different points.
Splitting the period into halves before squaring, the angles
divided by $P$ in each group have spacing $\gg_F l/Z_1$
modulo one. Apply the additive large sieve in $k$ and sum
the groups. The shift integral and the sum over extensions
cost bounded factors. This proves \eqref{eq:scalar}.
\end{proof}

The restriction to $\rho$ serves a second purpose.
When multiplication of ideals produces content $g$,
the character on $(g)$ is $\rho(g)$ for every character
in \eqref{eq:scalar} provided $(g,q_1)=1$.
Thus we can combine all terms on a primitive direction
before applying the large sieve. We do this next.

\section{Two applications of the explicit formula}\label{sec:majorant}

Throughout this section assume $(\mainH_F)$ and $q_1\le X$,
$|\xi|,|\tau|\le X$. Every character in a sum below is
understood on ideals prime to $(q_1)$. For a fixed smooth
$\Phi$ supported on a compact subinterval of $(0,1)$ put
\[
  P_{\Phi,\Psi}(\tau)=\sum_{\rp}^{(1)}
       \frac{\Psi(\rp)}{(\NN\rp)^{1/2+i\tau}}
                   \Phi\left(\frac{\log\NN\rp}L\right).
\]
The support can correspond to a very large prime. We will
majorize this sum by a constant and a polynomial of arbitrarily
small fixed power length. This step uses the location of the
zeros.

\begin{lem}\label{lem:positive}
For any fixed $\beta>0$ and every nonprincipal $\Psi$,
\begin{equation}\label{eq:positivepoly}
 |P_{\Phi,\Psi}(\tau)|\ll_{\Phi,\beta,F}
   1+\abs{\sum_{\NN\rd\le X^\beta}
       \frac{c(\rd)\Psi(\rd)}{(\NN\rd)^{1/2+i\tau}}},
             \qquad |c(\rd)|\ll_{\Phi,\beta}\Lambda_F(\rd)/L.
\end{equation}
The coefficients $c(\rd)$ can be chosen independently of
$\Psi$ and $\tau$.
\end{lem}

\begin{proof}
Normalize $\widehat f(v)=\int f(w)e^{-ivw}\dd w$.
For a Schwartz function with smooth compactly supported
Fourier transform, the explicit formula for the inducing
primitive character $\Psi^*$ gives, with $v_{\rd}=\log\NN\rd/L$,
\begin{align}
  \sum_\gamma f(L(\gamma-\tau))={}&O_{f,F}(1)\notag\\
   &-\frac1{2\pi L}\sum_{\rd}
    \frac{\Lambda_F(\rd)}{\sqrt{\NN\rd}}
     \left(\frac{\Psi^*(\rd)\widehat f(v_{\rd})}{(\NN\rd)^{i\tau}}
      + \overline{\Psi^*(\rd)}(\NN\rd)^{i\tau}
                         \widehat f(-v_{\rd})\right).\label{eq:explicit}
\end{align}
The sum runs over the nontrivial zeros $1/2+i\gamma$
with multiplicity. For the normalization integrate the
logarithmic derivative of the completed function against
$f(L((s-1/2)/i-\tau))$ on the two verticals of real parts
$2,-1$, using the functional equation on the left.
The test is entire and rapidly decreasing on every fixed
horizontal strip of its argument. Closing along a sequence
of heights avoiding zeros is justified by the unit interval
zero count and the local partial fraction expansion of the
logarithmic derivative. The two absolutely convergent prime
series on the right line give the displayed transforms
by moving the individual exponential integrals. The gamma
terms can be moved to the central line without crossing
a pole. By Stirling's bound and the shifts in
Section~\ref{sec:field}, the conductor and gamma terms
are $O_{f,F}(\log(3q_1(2+|\xi|+|\tau|))/L)$, which is
bounded here. The nonprincipal primitive completion is entire.
See also \cite[Lemma 4.1]{Chandler} for the related explicit
formula for a smooth prime sum.

Replacing $\Psi^*$ by the character omitting all primes of
$q_1$ costs $O_f(1)$ in \eqref{eq:explicit} since
$\sum_{p\mid q_1}(\log p)/\sqrt p\ll\log(2q_1)$,
including the geometric tails up to constants.
First take $\widehat f(v)=2\pi\Phi(v)/v$ for $v>0$,
extended by zero. The first prime sum then gives
$P_{\Phi,\Psi}$ up to $O_\Phi(1)$ apart from the sign.
Terms of rational degree two, including prime squares,
cost $O_\Phi(L^{-1}\sum_{p\le X}(\log p)/p)=O_\Phi(1)$
and the higher degrees converge absolutely.
The second prime sum vanishes.

Now take a real nonnegative Schwartz function $g$ with
$\widehat g$ smooth and supported in $[-\beta,\beta]$ and
$g(w)\ge |f(w)|$ for real $w$. For existence start with
the squared modulus of a Schwartz function of Fourier
support in $[-\beta/2,\beta/2]$, positive and bounded below
on $[-1,1]$ after dilation. Add its integer translates with
coefficients proportional to the suprema of $|f|$ on the
corresponding intervals. Their rapid decay gives all the
claimed properties. Under $(\mainH_F)$ every $\gamma$
is real, so $\sum_\gamma g(L(\gamma-\tau))$ bounds the
modulus of the first zero sum. Apply \eqref{eq:explicit}
to $g$. Its two prime sums are conjugates, which gives
\eqref{eq:positivepoly} with the stated support and
coefficient bound.
\end{proof}

\subsect{Products and primitive directions}
Write $u_0=2^{-1/2}$ and let $\omega_*(\rn)$ count the
distinct prime ideals dividing $\rn$ above rational primes
in $(Y,X^\kappa]$. Consider sums
\begin{equation}\label{eq:shortpol}
    A_\Psi(\tau)=\sum_{\NN\rn\le X^{a_0}}
            \frac{b(\rn)\Psi(\rn)}{(\NN\rn)^{1/2+i\tau}},
  \qquad |b(\rn)|\le u_0^{\omega_*(\rn)}
\end{equation}
on primitive ideals, with coefficients independent of the
characters and types in Lemma~\ref{lem:scalar}.
They can depend on $\rho$ and $\tau$.

On multiplying by the short polynomial in
\eqref{eq:positivepoly}, group the product
$\rn\rd=(g)\rb$ by primitive $\rb$.
The new coefficient of $\Psi(\rb)/(\NN\rb)^{1/2+i\tau}$ is
\begin{equation}\label{eq:group}
             \sum_{\rn\rd=(g)\rb}
                      \frac{b(\rn)c(\rd)\rho(g)}{g^{1+2i\tau}} .
\end{equation}
It is $O(u_0^{\omega_*(\rb)})$ as long as
$\NN\rb\le X$, with a constant independent of the frequency
and of the family. To prove this, the weight loses at most
a factor $u_0^{-1}$ since $\rd$ is a prime ideal power.
It remains to show that $\sum\Lambda_F(\rd)/g\ll L$
for the factorizations in \eqref{eq:group} at fixed $\rb$.

If $\rd=\rp^k$ over a split $p$, then $g=p^v$ with
$0\le v\le k$ by primitivity of $\rn$. When $v=k$, summing
$(\log p)/p^k$ over prime powers of norm up to $X^\beta$
and over the two orientations costs $O_\beta(L)$.
When $v<k$, we have $\rp^{k-v}\mid\rb$. For each possible
positive $k-v$ sum over $v\ge0$ at cost at most $2\log p$.
The total is $O(\log\NN\rb)$. At an inert prime $g=p^k$,
again with total cost $O_\beta(L)$. At each ramified prime
the content exponent is at least $\lfloor k/2\rfloor$
and at most $\lceil k/2\rceil$, giving a convergent sum.
In each case $\rn$ is determined by $g,\rd,\rb$.
This proves the coefficient bound and permits iteration,
since \eqref{eq:group} is common to the family at fixed $\rho$.

\begin{prop}\label{prop:product}
Let $A_\Psi,B_\Psi$ both be as in \eqref{eq:shortpol} and
let $\Phi_i$ be a fixed family of $s$ tests as above.
For $1\le J\le X$ we have
\begin{align}
  &\frac1{|\cX_\rho|}\sum_{\chi\in\cX_\rho}
    \sum_{|\xi|\le J}^{\rm adm}\ \sum_\Psi^\circ
       \abs{ A_\Psi(\tau) B_\Psi(\tau)
                          \prod_{i=1}^s P_{\Phi_i,\Psi}(\tau)}
       \notag\\
  &\hspace{25mm}\ll
                  (J+X^{2a_0}/l)L^{1/2}\ell^{C'} .\label{eq:product}
\end{align}
The circle omits the principal extension only.
\end{prop}

\begin{proof}
Take $0<\beta<a_0/(s+1)$ in Lemma~\ref{lem:positive}.
Expand the product of the majorants. Combine all chosen
short polynomials with $A_\Psi$ by \eqref{eq:group}.
The resulting norm bound is $X^{2a_0}$ and the new coefficients
are bounded by a fixed constant times the same weight.
After division by the square root of the norm the sum of
their squares is at most a constant times
\begin{equation}\label{eq:euler}
      \sum_{\NN\rb\le X}\frac{u_0^{2\omega_*(\rb)}}{\NN\rb}
                         \ll L^{1/2}\ell^{C'} .
\end{equation}
Use the Euler product and Mertens' theorem at the split
primes, with exponent $u_0^2=1/2$. The primes below $Y$
cost powers of $\ell$ and those above $X^\kappa$ a bounded
factor. Higher powers contribute bounded factors as well.
Apply Lemma~\ref{lem:scalar} to both polynomials and use
Cauchy--Schwarz. This proves \eqref{eq:product}.
\end{proof}

\section{Adding the numerators before taking absolute values}
\label{sec:gauss}

Let $A_h$ be complex numbers for reduced $h\bmod q$ and put
$V_0(q)=(\sum_h^*|A_h|^2)^{1/2}$. For a fixed $c\bmod A$
and a fixed extracted ideal $\rd$ let $\delta$ be its local
generator modulo $q_1=Aq$. Expand the function
\begin{equation}\label{eq:finite}
       \st_{h\bmod q} A_h
          \e\left(\frac{h[\delta v]_2}q+
                         \frac{c[\delta v]_1}A\right)
                    =\sum_{\chi}d_\chi\chi(v)
                          \qquad(v\in G_{q_1}).
\end{equation}
One estimate per numerator would lose too much when
$q$ is large. We retain the sum on the left.

\begin{lem}\label{lem:gauss}
Suppose $T_\chi\ge0$ and for each $\rf\mid(q_1)$
and restriction $\rho$ the average of $T_\chi$ over
$\cX_\rho$ is at most $U+V/l$, with $l$ defined by
\eqref{eq:smith} and $U,V\ge0$.
Then
\begin{equation}\label{eq:gauss}
            \sum_{\chi}|d_\chi| T_\chi
                  \ll_A V_0(q)(q U+\sqrt q\,V) .
\end{equation}
\end{lem}

\begin{proof}
Split the numerators into classes modulo $(q,A)$ at bounded
cost. Fix $h_0$ in one class, and use the distinct integer
units $B_h$ of \eqref{eq:bh} for that class.
The additive character for $h_0$ in \eqref{eq:finite} has
some conductor $\rf\mid(q_1)$, now including the factor
$\delta$. Every character for the other numerators in the
class is obtained by replacing $v$ by $B_hv$.
Consequently only characters from $G_{\rf}$ occur.
For $\chi\in\cX_\rho$ their coefficients for this class
satisfy
\begin{equation}\label{eq:gaussbound}
       |d_\chi|\le
      \frac{\sqrt{\NN\rf}}{\vp_F(\rf)}
                        \abs{\sum_h A_h \rho(B_h)} .
\end{equation}
Indeed, use the change of variable $v\mapsto B_hv$ in
the coefficient formula. The unnormalized Gauss sum at
$h_0$ has modulus at most $\sqrt{\NN\rf}$, also for an
induced multiplicative character. To see it, extend
$\bar\chi$ by zero and apply additive Parseval on
$\OO/\rf$. The $\vp_F(\rf)$ unit multiples of the primitive
additive character are distinct and have Fourier coefficients
of the same modulus. The sum of squares of all unnormalized
coefficients is $\NN\rf\,\vp_F(\rf)$.

Use \eqref{eq:Xsize} to sum \eqref{eq:gaussbound}, then
Cauchy--Schwarz in $\rho$. The characters of $(\Z/m_0)^\times$
lift to a subset of those of $(\Z/q_1)^\times$ and the
$B_h$ are distinct there. Orthogonality therefore bounds
the result by
\[
       \sqrt{\frac{\NN\rf\,\vp(q_1)}{\vp(m_0)}}\,
                       V_0(q)(U+V/l)
              \le \sqrt{l q_1}\, V_0(q)(U+V/l).
\]
Here $\vp(q_1)/\vp(m_0)\le q_1/m_0$ by \eqref{eq:smith}.
Since $1\le l\le q_1$, summing the bounded number of classes
proves \eqref{eq:gauss}.
\end{proof}

\subsect{Extracting the primes of the modulus}
We spell out the polynomials to which this lemma will be
applied. We now have $y=\exp(B\sqrt\ell)$. For the profile
under consideration separate $\rh=(g)\rh'$ with $\rh'$
primitive in \eqref{eq:dec}. The content $g$ here is fixed by the profile. Before any
extraction at $q_1$ we have two primitive factors
\begin{equation}\label{eq:AB}
                     \rh'\rs_1,\qquad \rs_2
\end{equation}
of norms at most $X^{a_0}$ for large $X$, by
\eqref{eq:smallh} and $\nu<a_0/2$. Impose the restrictions
on $\rh$ at the fixed $g$ in the first factor, where
$\rh'$ and $\rs_1$ can be recovered uniquely. To require the
total $r$ in \eqref{eq:rcount}, put weights
$(w/2)^{\Omega(\NN\rs_i)}$ on both lists and take the
coefficient of $w^r$. On $|w|=\sqrt2$ each polynomial has
the coefficient bound of \eqref{eq:shortpol}. The other factors
are the prime polynomials of Section~\ref{sec:majorant},
with $\Phi_{i_*}(v)$ replaced by $v\Phi_{i_*}(v)$ at the mark.

In each of the two short factors extract the entire part
over rational primes of $q_1$. Also extract the prime in
each occupied interval if its norm divides $q_1$.
Let $\rd$ consist of $(g)$ and all extracted ideals.
At fixed extraction the remaining two factors still satisfy
\eqref{eq:shortpol}. Their coefficients can depend on the
extraction, and no new multiplicity occurs because the
parts are uniquely recoverable. The remaining large primes
are exactly of the type in Proposition~\ref{prop:product}.
On the critical line the extraction costs $(\NN\rd)^{-1/2}$.
For fixed $g$ and each factor the sum of the inverse
square roots of the possible extracted norms over a prime
$p\mid q_1$ is at most $1+O(1/\sqrt p)$, since the number
of ideals of norm $p^v$ is at most $v+1$. The number of
factors is bounded. Thus at fixed $g$ we have
\begin{equation}\label{eq:R1}
      \sum_{\mathrm{extractions}}\frac1{\sqrt{\NN\rd}}
               \ll\frac{R_1(q)}g,\qquad
                   R_1(q)=\prod_{p\mid q}(1+C_2'/\sqrt p)
\end{equation}
with a fixed constant $C_2'$, absorbing the primes of $A$.
We have kept the factor $(\NN((g)))^{-1/2}=1/g$.
The sum includes the option to leave an interval prime
unextracted and vary it in the remaining polynomial. The
fixed weights from the extracted primes are bounded by one.
Expanding the product shows that
\begin{equation}\label{eq:Rsum}
    \sum_{q\le T}R_1(q)^2\ll T,\qquad
      \sum_{q\le T}R_1(q)^2/q\ll\log(2T).
\end{equation}
Indeed the coefficients of the divisor expansion are
supported on squarefree integers and $O(1/\sqrt p)$ at $p$,
and their harmonic sum converges.

\section{The cost of a phase on the short coordinate}\label{sec:phase}

Take a fixed smooth $G$ supported in $[-2,2]$, equal to one
on $[0,1]$. At a point $z=x+\omega y'$ consider
\begin{equation}\label{eq:phaseW}
             W_v(z)=C(x/N)G(y'/M)\e(v y'/M),
              \qquad K_1=N/M,\quad V=1+|v|.
\end{equation}
The integral in angle and Mellin inversion now use the
critical line. With $u=\log(\NN z/N^2)$ put
\[
   \FF_\xi(\tau,v)=\frac{1}{2\pi P}
      \int e^{(1/2+i\tau)u} W_v(z)e^{-i\xi\theta}\dd u\,\dd\theta .
\]
Thus in the expansion of Section~\ref{sec:field} this
transform is integrated in $\tau$ against
$(\NN z/N^2)^{-1/2-i\tau}$, with the angular character
and the class factor $1/h_F$.

\begin{lem}\label{lem:phase}
For every $D>0$,
\begin{equation}\label{eq:phase}
 \abs{\FF_\xi(\tau,v)}
        \ll_D \frac1{K_1V}
          \left(1+\frac{|\xi|}{K_1 V}+\frac{|\tau|}V\right)^{-D}.
\end{equation}
\end{lem}

\begin{proof}
Put $s=K_1\theta$, so the Jacobian supplies $1/K_1$.
On a fixed compact set in $(u,s)$ the amplitude and its
derivatives of all fixed orders are bounded. The phase
apart from a linear form and the factor $2\pi v$ is
\[
   \frac{y'}M=K_1 e^{u/2} f_0(s/K_1),
  \qquad f_0(\theta)=
      \frac{\sin\theta}{\Imp\omega}\quad\text{or}\quad
               \frac{2\sinh\theta}{\omega-\bar\omega}.
\]
The Hessian determinant is
\[
        \frac{e^u}4\big(f_0 f_0''-(f_0')^2\big)=-c_F^2 e^u .
\]
The lower bound for its modulus persists as $1/K_1\to0$.
When $|v|\ge1$ and $|\xi|/K_1+|\tau|\ll V$, stationary
phase as in Section~\ref{sec:smooth} gives $O(1/V)$ on
the scaled domain. The trivial bound covers $|v|\le1$
in that range. When $|\xi|/K_1+|\tau|$ exceeds a sufficiently
large multiple of $V$, integrate by parts $D+2$ times,
increasing to the next integer if needed.
\end{proof}

\subsect{The nonprincipal contribution at a given denominator}
Let $q\le X/A$, $|v|\le M$ and combine the phases of
\eqref{eq:finite} with the test \eqref{eq:phaseW} and a
single $U_\iota$. More precisely, start with
\begin{equation}\label{eq:qsum}
  \frac1N\sum_{x\equiv t\bmod A,\,j\in\Z}
     W_v(x+\omega j)U_\iota((x+\omega j))
                 \st_{h\bmod q}A_h\e(hj/q).
\end{equation}
Expand the class, extract the ideals, and separate the
characters and extensions as in Sections~\ref{sec:field}
and \ref{sec:gauss}.
Under $(\mainH_F)$ the total contribution of the nonprincipal
extensions in \eqref{eq:qsum} is bounded by
\begin{equation}\label{eq:qbound}
 \ll \frac{V_0(q) R_1(q)}g L^\alpha\exp(C'\sqrt\ell)
                        \left(q V+\frac{\sqrt q\,X^{2a_0}}{K_1}\right).
\end{equation}

To verify this bound, fix the extraction and the variable
$w$ on the circle of radius $\sqrt2$ in Section~\ref{sec:gauss}.
The prefactor from Mellin inversion after division by $N$
is $(\NN\rd)^{-1/2}$ in modulus. The other sums are exactly
those of Proposition~\ref{prop:product}. For each $\tau$ sum
first over $|\xi|\le K_1 V$ and then over dyadic enlargements,
up to $X$. By \eqref{eq:product} on each such range, the
average over $\cX_\rho$ of the integral of the absolute
products with \eqref{eq:phase} is
\[
 \ll L^{1/2}\ell^{C'}\,
       \frac{V}{K_1V}\left(K_1V+\frac{X^{2a_0}}l\right)
     = L^{1/2}\ell^{C'}
                   \left(V+\frac{X^{2a_0}}{K_1 l}\right)
\]
up to a fixed factor. Indeed the integral in $\tau$ costs
$O(V)$, and the dyadic enlargements are summed using
the remaining decay. We may at first truncate at
$|\xi|,|\tau|\le X$. The omitted tails save any fixed
power by \eqref{eq:phase}, since $K_1V\ll N$, $V\ll N$
and trivial bounds on all the sums, their lengths and
the number of finite characters are polynomial in $X$.
These trivial bounds are multiplied by $V_0(q)$ by
Cauchy--Schwarz on the original numerators.

Apply Lemma~\ref{lem:gauss} and sum over extractions
by \eqref{eq:R1}. Finally the Cauchy coefficient formula
at $|w|=\sqrt2$ costs $2^{-r/2}$. By \eqref{eq:rcount},
\begin{equation}\label{eq:alpha}
           2^{-r/2} L^{1/2}\ell^{C'}
             \ll L^{(1-\log 2)/2}\exp(C''\sqrt\ell).
\end{equation}
This proves \eqref{eq:qbound}. The two-list construction
matters for this exponent. Taking a circle of radius $b_0$
between one and two would give the exponent
$b_0^2/4-\log b_0$ by \eqref{eq:euler}. Its minimum is
attained at $\sqrt2$.

\section{Short arcs and the exceptional set}\label{sec:circle}

Let $\mathcal M\subset[1,M]\cap\Z$ have size $S$.
For a fixed profile take $|u_j|\le1$ supported on
$\mathcal M$ and write
\[
  A(\beta)=\sum_{j\in\mathcal M}u_j\e(-j\beta),
    \quad J_0=\log(2M),\quad
      T=\lfloor\sqrt M J_0^{1/4}\rfloor .
\]
We may assume $M$ large. Partition $\R/\Z$ measurably into
cells around the reduced fractions $h/q$, $q\le T$.
For each such fraction its cell contains the arc of radius
$1/(2qT)$ and is contained in the arc of radius $1/(qT)$,
up to endpoints. The smaller arcs have disjoint interiors
by spacing, and the larger ones cover by Dirichlet approximation.
Write $\beta=h/q+v/M$ in a cell. Put $A_h=A(h/q+v/M)$ in
that cell and zero outside it. Thus the quantity $V_0(q)$
of Section~\ref{sec:gauss} now depends also on $v$, and
\begin{equation}\label{eq:parseval}
   \sum_{q\le T}\int V_0(q,v)^2\dd v\le MS,\qquad
                  |v|\le M/(qT)\ \text{on the support}.
\end{equation}
This is Parseval. Fourier inversion gives
$\sum_j u_j\sA_j(U_\iota)$ by summing
\eqref{eq:qsum} over $q\le T$ with measure $\dd v/M$.
The smooth $G$ is one on the desired ordinates and all
other ordinates disappear in this inversion.

\subsect{Nonprincipal extensions}
Use \eqref{eq:qbound} before taking any absolute values on
the individual numerators. By Cauchy--Schwarz,
\eqref{eq:parseval} and \eqref{eq:Rsum}, apart from
$L^\alpha\exp(C'\sqrt\ell)/g$ the contribution is
\begin{align*}
 &\ll \sqrt{\frac S M}
  \left(\sum_{q\le T}R_1(q)^2
    \left[
       q^2\left(\frac M{qT}+\left(\frac M{qT}\right)^3\right)
                    +\frac{q X^{4a_0}}{K_1^2}\frac M{qT}
    \right]\right)^{1/2}\\
 &\ll \sqrt{\frac S M}
     \left(MT+\frac{M^3}{T^3}\log(2T)
                           +\frac{M X^{4a_0}}{K_1^2}\right)^{1/2}
     \ll \sqrt S\,M^{1/4}J_0^{1/8}.
\end{align*}
The linear term in $M/(qT)$ includes arcs shorter than
$1/M$ in the original frequency. The choice of $T$ balances
the first two terms. For the last term,
$X^{2a_0}/(K_1 M^{1/4})\ll N^{4a_0-1/4}$, since $M\le N$.
Thus the estimate holds up to the largest heights.
The coefficients $u_j$ and hence \eqref{eq:parseval} can
depend on the profile. Sum this estimate over profiles
only now. At each $g$ use \eqref{eq:profiles}, then
$\sum_{g\le(\log(3M))^{C_*}}1/g\ll 1+\ell$.
This preserves the power of $L$ in \eqref{eq:cond}.

\subsect{The principal extension}
For each $h/q$ its contribution to \eqref{eq:qsum}, apart
from the coefficient $A_h$, is exactly
\begin{equation}\label{eq:prin}
               M\int G(u)G_{h,q}(u)\e(vu)\dd u
\end{equation}
by \eqref{eq:normal} and \eqref{eq:G}. This equality uses
the original weights, with all the extractions reunited.
By differentiating the radial test in \eqref{eq:G}
to any fixed order and using \eqref{eq:g1}, the integral
without $M$ is $O_D(C_1^{\omega(q)}q^{-2}(1+|v|)^{-D})$.

Extend the integral in $v$ for each fraction to the real
line, with the full coefficient $A(h/q+v/M)$.
It is important here to do this before separating the
ordinates. On the added parts $q\ge M/(2T|v|)$, and for
each fixed $v$ the additive large sieve gives
\[
       \sum_{q\le T}\st_{h\bmod q}|A(h/q+v/M)|^2
                                    \ll (M+T^2) S .
\]
For $0<\delta_1<1/4$ use
$C_1^{\omega(q)}\ll_{\delta_1}q^{\delta_1}$.
\par\noindent
Cauchy--Schwarz now bounds the cost of extending the
integrals for this profile as follows.
\begin{align*}
 &\ll_{\delta_1}\sqrt{(M+T^2)S}
   \int_{\R}\frac1{(1+|v|)^4}
       \left(\sum_{q\ge M/(2T(1+|v|))}
                        q^{-3+2\delta_1}\right)^{1/2}\dd v\\
 &\ll_{\delta_1}\sqrt{(M+T^2)S}\,(T/M)^{1-\delta_1}
     \ll_{\delta_1} \sqrt S\,M^{\delta_1/2}J_0^{1/2}.
\end{align*}
Here there is no factor $1/g$. But even multiplying by
$(\log(3M))^{C_*}$ for the possible contents costs less
than the gap between $M^{\delta_1/2}J_0^{1/2}$ and $M^{1/4}$
for large $M$. The cost at each fixed $g$ in
\eqref{eq:profiles} is absorbed by the exponential in
\eqref{eq:cond}.

Fourier inversion on the full real line in \eqref{eq:prin}
now gives
\[
       \sum_{j\in\mathcal M} u_j\sum_{q\le T}\st_{h\bmod q}
                                  \e(-hj/q)G_{h,q}(j/M).
\]
Choose the $u_j$ separately for each profile by duality.
As in Section~\ref{sec:rebuild}, we may sum the errors
in \eqref{eq:tails} over the profiles without a factor for
their number. Both tails are $o(1)$ on every ordinate
since $T\ge\sqrt M/2$. This gives the additional $o(S)$
in \eqref{eq:cond}. Proposition~\ref{prop:cond}
follows.

\section{A single rectangle and the hypotheses on zeros}\label{sec:rectangle}

\subsect{Proof of Theorem~\ref{th:box}}
Take $F=\Q(i)$, $\omega=i$, $A=1$ and $M=H$.
Use smooth weights $C(n/N)G(m/H)$ approximating the two
intervals on fixed grids. Here $G$ can be any such test,
and $H$ can reach $N$. The first coordinate stays in
a fixed positive interval in units of $N$, so
\eqref{eq:normal} and Lemma~\ref{lem:phase} at $v=0$
apply throughout this range. All the angles stay in a compact
subinterval of $(-\pi/2,\pi/2)$ and $K_1\theta$ is bounded.
A possible contribution at $m=0$ is $O(N)$ for bounded tests.

In \eqref{eq:qsum} use just $q=1$, $A_0=1$, $v=0$.
There are no finite characters and only the types $4k$
are admissible. Thus \eqref{eq:qbound} needs only $(\stripH)$.
Sum first over the profiles at each content and then
over the contents with the factor $1/g$, as in
Section~\ref{sec:circle}. After division by $H$ the
nonprincipal error is
\begin{equation}\label{eq:boxerror}
       \ll L^\alpha\exp(C'\sqrt\ell)
                        \left(\frac1H+\frac{X^{2a_0}}{N}\right)=o(1).
\end{equation}
The principal term for each profile after division by $NH$
is the ideal sum \eqref{eq:Bj} with $\Sigma_j=1$ and with
$T_j$ replaced by $\int G(u)T_{Hu}\dd u$, by
\eqref{eq:normal}. Its integral is $(\int C)(\int G)$.
The unrestricted calculation of Sections~\ref{sec:mark}
and \ref{sec:law} gives exactly $\cB_{\rm box}$. The excess
of multiplicities in that model is finite almost surely by
the geometric laws at each rational prime.
Use the same positive mass argument as in
Section~\ref{sec:assemble}, first on the smooth tests and
then on the two grids. The boundary error for a relative
mesh $\gamma$ is $O(\gamma NH+N+H)$ on the original
population, and $H\to\infty$. This proves \eqref{eq:box}.

\subsect{Angular characters without finite twists}
Here is the precise connection with recent work. For
$E:y^2=x^3-x$, let $\chi_E$ be a unitary CM character
over $\Q(i)$ of angular type one. Its fourth power, taken
primitive, sends $(z)$ to $(z/|z|)^4$. Indeed at odd
split primes a generator and the CM Frobenius value before
unitary normalization differ by a unit, which disappears
on raising to the fourth power. At inert primes the same
fourth power is one and primitive continuation restores
the factor at two. See \cite[Theorem A and (2.1)]{Chandler}
for the decomposition including the finite conductors.
The symmetric power of degree $4k$ for $k\ge1$ has, from
the two extreme monomials, the factor of $\chi_E^{4k}$.
The other noncentral pairs give entire completed Hecke
factors. The middle term gives the completed Riemann zeta
function, with poles only at zero and one in unitary
normalization. A zero of the indicated factor in the
open strip thus persists in the product. Conjugation
gives the negative types as well.

It follows that the symmetric power assertion of OpenAI
\cite[Definition 1.2 and Theorem 1.3]{OAI386}, with its
arithmetic variable shifted by $2k$, implies $(\stripH)$.
The higher symmetric powers needed here are outside the
formalization described in the accompanying Lean guide.
No Riemann hypothesis for the principal character was
used in \eqref{eq:boxerror}.

\subsect{What would supply the finite twists?}
For an imaginary quadratic field the CM case of Chen's
asserted theorem \cite[Theorem 1.1]{Chen} would give
the full $(\mainH_F)$. We take the theorem as a hypothesis.
See also \cite[Corollary 1.2]{Chen} for a reduction under
further assumptions. We give the implication
to make clear which input is needed for separate lines.
A unitary character $\alpha_1$ of angular type one exists
over every such field. Choose an integer modulus large
enough to separate the units, extend the inverse angular
character on their images to the finite unit group, and
apply Section~\ref{sec:field}. A primitive character of
this type, multiplied by the square root of the norm,
gives a CM newform of weight two by Hecke and Shimura
\cite[Theorem 1.4]{Schutt}. No rationality of the Fourier
coefficients is needed.

Let $\psi$ be a primitive character of type $k\ge0$, using
conjugation for negative $k$. Use $\alpha_1^c$ for the
character obtained by conjugating ideals, and take primitive
characters for products. Write $I$ for quadratic induction.
If $k\ge1$ put $\beta_1=\psi\alpha_1^{-(k-1)}$, again of
type one. The two extreme monomials in the symmetric power
show that
\[
             \operatorname{Sym}^{k-1}(I\alpha_1)\otimes I\beta_1
                     \quad\text{contains}\quad I\psi .
\]
For $k=1$ the first factor is trivial. For $k>1$ use
\cite[(2.1)]{Chen} and the decomposition of a tensor of
two inductions. When $k=0$ take $\beta_1=\psi/\alpha_1^c$
of type one and use directly
\[
   I\alpha_1\otimes I\beta_1
              =I(\alpha_1\beta_1)\oplus I(\alpha_1^c\beta_1).
\]
The second summand gives $L(s,\psi)$ also if reducible.
These decompositions follow by restriction to the subgroup
of index two and pairing the lines exchanged by the other
coset. The remaining factors are unitary Hecke or Dirichlet
factors without poles in the open strip. Finite omitted
Euler factors are invertible there, since the inducing
characters are unitary and CM parameters have zero monodromy.
This proves the implication. It gives no such reduction
for the nonzero logarithmic types of real quadratic fields.
We are using these recent assertions only to explain the
hypotheses of the conditional results. Their proofs are
not prerequisites for Theorem~\ref{th:forms}.

\section{Prime ideal factors and moving sectors}\label{sec:sectors}

\subsect{Which prime ideals are retained?}
At a split rational prime a norm does not record how the
multiplicity is shared between the two primes above it.
The calculation with profiles keeps this information whenever
the rational prime repeats. To state this precisely take $z$
as in \eqref{eq:coord}, and set
\begin{equation}\label{eq:J}
     J_y(z)=\prod_{\substack{p\le y\ {\rm or}\ p^2\mid\NN z}}
                 \prod_{\rp\mid (p)} \rp^{v_\rp((z))}.
\end{equation}
The corresponding random ideal uses $n=U_p$ in \eqref{eq:coord}
at each rational prime with the same $U_p$ as in
\eqref{eq:locals}. For the Gaussian box take $z=n+im$ and use
the same two independent local coordinates as for
$\cB_{\rm box}$. In both cases the ideal is almost surely
finite by the square divisibility bounds.

\begin{cor}\label{cor:ideal}
Theorems~\ref{th:forms}--\ref{th:box} and
Corollaries~\ref{cor:max} and \ref{cor:gcd} hold with
$J_y$ and its model added to the discrete data.
\end{cor}

\begin{proof}
A profile already specifies $\rh_0$ and $g$. Thus it
specifies the part of \eqref{eq:J} at $p\le y$. At
$y<p\le Y$ a repeated prime in a represented norm has
exponent two with $p\mid g$, so the whole local ideal is
$(p)$ since $\NN(p)=p^2$. Any repetition above $Y$
on the original points is covered by the same inequality
\eqref{eq:unweight} since $W\le1/2$ in that case.

In Lemma~\ref{lem:local}, changing the second coordinate
to $j$ at $p\le Y$ preserves the element modulo $p^t$ with
$t=v_p(A)+2\lfloor\log Y/\log p\rfloor$. If the valuation
at an ideal prime of ramification index $e$ and residue degree
$f$ changes, at least one of the two valuations there is
$\ge et+1$. Its norm valuation is at least $f(et+1)>t$.
Thus the same summable bound \eqref{eq:val} proves the
coupling of the ideals. In the box case we already have
the right local elements. In Section~\ref{sec:law} these
observations are entirely in the range $p\le Y$ apart
from an event of probability $o(1)$. The comparison
conditional on the outer ranges and the estimates for
each profile are unchanged. A decrease of $y$ just
requires projection of the ideal, retaining the full local parts
at all rational primes whose squares divide the norm. For Corollary~\ref{cor:gcd}, changing
$z'$ to $dz'$ multiplies its local ideal at each $p\mid d$
by the corresponding part of $(d)$, at primes already
recorded in full.
\end{proof}

\subsect{An angular consequence}
In $\Z[i]$ take all associates separately. For $s\in\R$ and
$0<\gamma\le 2\pi$, let
\[
  S(s,\gamma;R)=\{z\in\Z[i]:0<\NN z\le R,\quad
                       \arg z\in[s,s+\gamma)\bmod 2\pi\}.
\]
Put $L_R=\log R$, $\ell_R=\log L_R$. In the box model use
Poisson mean $\ell_R$. Write $\widetilde{\cA}(z)$ for
$\cA(\NN z)$ augmented by \eqref{eq:J}, and
$\widetilde{\cB}$ for the corresponding box model.

\begin{cor}\label{cor:sector}
For fixed $B>0$, uniformly in $s$ and in tests as in
Corollary~\ref{cor:ideal},
\begin{equation}\label{eq:sector}
     \frac{2}{R\gamma}\sum_{z\in S(s,\gamma;R)}
               f(\widetilde{\cA}(z))
        =\EE f(\widetilde{\cB})+o(1)
\end{equation}
in each of the following ranges.
\begin{enumerate}
\item Unconditionally, $y=L_R^B$ and
$\gamma\ge R^{-1/3-o(1)}$.
\item Under $(\stripH)$, $y=\exp(B\sqrt{\ell_R})$ and
\begin{equation}\label{eq:sectorthin}
       \frac{\log(\gamma\sqrt R)-\alpha\ell_R}
                     {\sqrt{\ell_R}}\longrightarrow+\infty .
\end{equation}
\end{enumerate}
\end{cor}

\begin{proof}
By subdivision take $\gamma\le1$. Use $N=\sqrt R$ and
$M=N\gamma$, allowing $M$ up to $N$. The constant in
$X=C_0 N^2$ changes the Poisson mean by $o(1)$ and we
can project the slightly larger local data to the desired
cutoff. First use the test
\[
        C(\NN z/R)G((\arg z-s)/\gamma)
\]
with smooth functions supported inside $(0,1)$, periodizing
the angular test. On both Mellin lines used above its
transform has bound
\[
           \ll_D \gamma(1+\gamma|\xi|+|\tau|)^{-D}
\]
by separate integrations by parts. The rotation contributes
only a phase. For the principal term at norm $Rw$ the
average over the angle period is
$(2\gamma/\pi)C(w)\int G$. After division by $NM$ this
gives \eqref{eq:Bj} with density one and radial test
$C\int G/2$, since $\rho_F=\pi/4$. Thus the box calculation
applies with mass $(\int C)(\int G)/2$.

In the first range apply the proof of
Proposition~\ref{prop:period} with $q=A=1$. The points
lie inside a rotated rectangle of side lengths $O(N),O(M)$.
The separation argument in \eqref{eq:rect} therefore gives
exactly the same bound on multiples. After this geometric
step, only \eqref{eq:basictrans} was needed of the test
to estimate the nonprincipal terms. The display above
gives it with $K_1=1/\gamma$, and $M\ge N^{1/3-o(1)}$
suffices for each fixed profile accuracy. In the second
range apply the proof of \eqref{eq:boxerror} with the
same transform bound, again at denominator one.
Condition \eqref{eq:sectorthin} absorbs the factor
$L^\alpha\exp(C'\sqrt\ell)$ in the term with $1/M$
for every fixed accuracy.

Finally a strip of relative width $\delta$ in the angular
or squared radial variable at either endpoint contains
$O(\delta NM+N)$ points by area and boundary length.
This includes the part near the origin. Use the same
positive estimate for the missing mass as in
Section~\ref{sec:assemble}, then let the boundary widths
tend to zero. This proves \eqref{eq:sector}.
\end{proof}

\subsect{The two parities}
Let $\omega_F,\Omega_F$ count the Gaussian prime factors
of $z$ without and with multiplicity. For the greatest
positive integer $h$ dividing $z$ we have
\begin{align}
  \omega_F(z)&=\omega(\NN z)+\#\{p\mid h:p\equiv1\bmod4\},\notag\\
  \Omega_F(z)&=\Omega(\NN z)-\sum_{p\equiv3\bmod4}v_p(h).
                                                  \label{eq:four}
\end{align}
Indeed a split prime gives a second distinct prime ideal
precisely when both orientations occur, an inert prime
has norm $p^2$, and the ramified prime has norm two.
The integer $h$ is read from $J_y(z)$ since $p\mid h$
forces $p^2\mid\NN z$. For instance $3+3i$ has norm $18$,
with three rational prime factors and two Gaussian prime
factors counted with multiplicity. All four counts can
thus be used together, even with the restriction $h=1$.

In both ranges of Corollary~\ref{cor:sector} we get the
convergence asked for in \cite[Question 5.1]{BG}.
Indeed let $T$ be a continuous map of a compact metric space
$Y_1$ to itself with a unique invariant probability $\nu_1$.
For $b\in C(Y_1)$ the averages of $b(T^{\Omega_F(z)}x)$
over $S(s,\gamma;R)$ converge to $\int b\dd\nu_1$ uniformly
in $s$ and $x$. To see this, the model for $\Omega_F$
in \eqref{eq:four} is $\Pi$ plus an independent nonnegative
integer. An inert prime of multiplicity $e\ge1$ in $h$
contributes $2e-1-e=e-1$ to this translation.
The distribution therefore changes by $o(1)$ in total
variation under each fixed positive shift. Average over
the first $k$ shifts and apply uniform convergence of the
Ces\`aro averages as $k\to\infty$. This convergence follows
since any weak limit of empirical measures on orbit
intervals of lengths tending to infinity is invariant.

In particular $(\stripH)$ suffices for the entire range
$\gamma\ge R^{-1/2+\eta}$ for fixed $\eta>0$ in that
question. At width comparable to $R^{-1/2}$ a sector
can isolate a single row, as in \cite[(5.2)]{BG}.
Taking $R=r^2+1$ for an integer $r\ge2$ and angles from
$\arctan(1/(2r))$ up to but excluding $\arctan(2/r)$ gives
precisely $n+i$ with $r/2<n\le r$. Here $h=1$ and Gaussian
parity is $\lambda(n^2+1)$. Both estimates in
Corollary~\ref{cor:sector} stop short of this case.

\appendix
\section{Prime sums with a logarithmic finite modulus}\label{sec:strip}

Here we justify \eqref{eq:saved} unconditionally.
Results of Vinogradov--Korobov type give much wider regions
in the angular aspect, see Coleman \cite{Coleman} and
\cite[Theorem 2.5]{KOP}. We give the weaker argument we need
to cover explicitly the precise unit and angular conventions
of \eqref{eq:unit}, including odd types. It adapts the proof
of \cite[Appendix A]{PoulyRoots} from powers of $\ell$ in the
finite modulus to powers of $L$. The real finite characters
will require a separate input.

Fix $D_3>0$ and let $q_1\le L^{D_3}$, $|\xi|\le X$.
For any nonprincipal $\Psi$ the needed region is
\begin{equation}\label{eq:zerofree}
 L(s,\Psi)\ne0\qquad
       \Rep s\ge1-\delta_0/10,\quad |\Imp s|\le 2L^{D_3},
       \quad \delta_0=\ell^2/L .
\end{equation}
We omit the local factors at primes of $q_1$, which
introduce no zeros here. Write $W_0=\exp(L/\ell^4)$ and
$r_1=1/\log W_0$.

\subsect{Nonzero angular type}
We use the polynomial sum estimate \cite[(A.3)]{PoulyRoots}.
For a real polynomial $P_k$ of degree $k\ge3$, leading
coefficient $\gamma_k$, and a positive integer $B_1$ it states
\begin{equation}\label{eq:vin}
 \abs{\sum_{n\le B_1}\e(P_k(n))}
     \ll \exp(O(k^{10})) B_1^{1-c/k^3}
 \quad\text{if}\quad
     B_1^{1/100}\le|\gamma_k|B_1^k\le B_1^{1/5}.
\end{equation}
Here $c>0$ is absolute. The dependence on $k$ is needed
since $k$ will grow as a power of $\ell$.

For $R\ge W_0$, $R<R'\le2R$, $0<|\xi|\le 2X$ and
$|\tau|\le6L^{D_3}$ we claim
\begin{equation}\label{eq:dyad}
        \sum_{R<\NN\ra\le R'}\Psi(\ra)(\NN\ra)^{-i\tau}
                             \ll R^{1-c'/\ell^{C'}} .
\end{equation}
In each class use the lattice $\rB$ and one angle period
as in \eqref{eq:count}. Split into residues modulo $q_1\rB$.
For generators in an allowed residue their ratios are one
modulo $(q_1)$ in the local rings there. Thus the
coprimality condition is fixed and only the phase
$\xi\theta-\tau\log\NN z$ varies. Let $S=\sqrt R$ and
$T_1=\max(|\xi|,|\tau|)$. If $T_1\le S^{1/4}$, replacing
by integrals in each residue costs in total
$O_F(q_1^2(1+T_1)S)$ by the boundary lengths and the
gradient bound on the scaled annulus. The integrals cancel.
If $e^{i\xi P}=1$ this follows by angular integration.
Otherwise a unit of angle $P$ permutes the allowed residues,
multiplying their phase constants by $e^{-i\xi P}$.
The constants can be defined before reduction to the period.

If $T_1>S^{1/4}$ put
\[
  \gamma=\frac{\log T_1}{\log S},\qquad k=\lceil8\gamma\rceil+1,
  \qquad B_1=\lfloor S^{1-\gamma/(k+1/2)}\rfloor,\qquad
                \nu_1=\frac{\gamma}{2k+1}.
\]
We have $3\le k\ll\ell^4$ and $1/36\le\nu_1\le1/16$.
Take lines in the integer direction of $\rB$ with primitive
step the least positive integer $b_1$ in that ideal.
In each residue the step is $q_1 b_1$. The degree $k$
Taylor coefficient of the phase in units of $2\pi$ at $z$
is, up to sign and the factor $(q_1b_1)^k/(2\pi k)$,
\[
   \Rep\big((-2\tau-i\xi) z^{-k}\big)
   \quad\text{or}\quad
       (-\tau+\xi/2)z^{-k}+(-\tau-\xi/2)\bar z^{-k}.
\]
Delete angles within $S^{-1/200}$ of a zero of this
expression, also just outside the period. There are
$O_F(k)$ intervals, with total point count
$O_F(k(S^{2-1/200}+S))$. The imaginary expression varies
sinusoidally in angle after multiplication by the radial
factor. In the real case the two exponentials have at most
one cancellation, and when their signs differ the relative
loss against the larger term is controlled by the factor
$1-\exp(-2k|\theta-\theta_0|)$ at distance
$|\theta-\theta_0|$ from the zero.
Thus on the retained parts the coefficient satisfies
\[
     T_1 S^{-k-1/200-o(1)}
                \le |\gamma_k|\le T_1 S^{-k+o(1)} .
\]
In particular $\log(q_1^k)=O_{D_3}(\ell^5)=o(\log S)$,
which is the required uniformity in the larger modulus.

Use full blocks of $B_1$ consecutive indices, dropping
$O_F(q_1^2 k S B_1)$ points in partial blocks, since
there are $O_F(k)$ components per line. This saves a power
of $S$. On each block the Taylor remainder is
$\ll T_1(C_F q_1 B_1/S)^{k+1}=S^{-\nu_1+o(1)}$.
The quantity $|\gamma_k|B_1^k$ is between
$S^{\nu_1-1/200-o(1)}$ and $S^{\nu_1+o(1)}$,
within the range of \eqref{eq:vin}. Since $\log S\ge
L/(2\ell^4)$ dominates any fixed power of $\ell$,
the exponential factor in that estimate is absorbed.
This proves \eqref{eq:dyad}, also for the squared character
when the initial type satisfies $0<|\xi|\le X$.

\subsect{The logarithmic derivative}
By partial summation of \eqref{eq:dyad} from $W_0$ and
the trivial count below it, $|L(s,\Psi)|\ll\log W_0$
for $\Rep s\ge1-r_1$, $|\Imp s|\le6L^{D_3}$ in nonzero
type. For type zero the functional equation and convexity
give a bound by a fixed power of $L$ on the same region,
since the conductor norm is $\le q_1^2$. The same bounds
apply to $\Psi^2$, multiplying by $(s-1)/(s+1)$ first
if it is principal.

At $s_0=1+\delta_0+i\tau$ with $|\tau|\le4L^{D_3}$
we therefore have for $\chi_1=\Psi$ or $\Psi^2$
\begin{align}
  -\Rep\frac{L'}{L}(s_0,\chi_1)
    \le {}&\ind_{\chi_1\ {\rm principal}}
                      \Rep\frac1{s_0-1}\notag\\
          &-\sum_{|\rho-s_0|\le r_1/4}
                       \Rep\frac1{s_0-\rho}
                         +O(\ell/r_1).\label{eq:logd}
\end{align}
The sum runs over the zeros. Indeed, the Euler product
bounds the modulus at the centre from below by
$\gg_F\delta_0$ before removal of a pole and by $L^{-O(1)}$
afterwards. In the disk of radius $r_1/2$ Jensen's formula
bounds the number of zeros out to $r_1/4$ by $O(\ell)$.
Divide out their Blaschke factors in the larger disk.
The boundary bound is unchanged and the central modulus
does not decrease. A logarithm of the quotient exists
on the half-radius disk, and its derivative at the centre
is $O(\ell/r_1)$ by Borel--Carath\'eodory. The denominators
of the Blaschke factors contribute $O(1/r_1)$ each.
This proves \eqref{eq:logd}.

Suppose $\beta+i\tau$ violates \eqref{eq:zerofree}.
Use $3+4\cos x+\cos(2x)\ge0$ at the prime ideal powers,
keeping this zero for $\Psi$ at $1+\delta_0+i\tau$ and
dropping the zeros for $\Psi^2$ at $1+\delta_0+2i\tau$.
The pole of $\zeta_F$ and \eqref{eq:logd} give
\[
  0\le \frac3{\delta_0}-\frac4{1.1\delta_0}
       +\ind_{\Psi^2\ {\rm principal}}
                \frac{\delta_0}{\delta_0^2+4\tau^2}+O(1+\ell/r_1).
\]
Since $\delta_0\ell/r_1=1/\ell$, this is impossible
unless $\Psi$ is real of type zero and $|\tau|<\delta_0/2$.
For $0<|\tau|<\delta_0/2$ use $1+\Psi\ge0$ on prime ideal
powers and keep both conjugate zeros at centre $1+\delta_0$.
This would imply
\[
         0\le\frac1{\delta_0}
               -\frac{2}{(1.1^2+1/4)\delta_0}+O(1+\ell/r_1),
\]
again impossible. At $\tau=0$ use Siegel's theorem over the
fixed field in the form \cite[Lemma 3.1]{KOP}. The distance
of a real zero from one is $\gg_{\eta,F}(q_1^2)^{-\eta}$
for each $\eta>0$. Choose $2D_3\eta<1/2$.
This proves \eqref{eq:zerofree} and accounts for the possible
ineffectivity.

\subsect{Completion of the prime estimate}
Apply the explicit formula for $\Lambda_F$ with smooth test
$V(y)y^{-it'}/\log(P_2 y)$ at scale $P_2$.
Equivalently shift the Mellin integral of the logarithmic
derivative for the primitive character to $\Rep s=-1/4$.
There is no principal pole. The gamma shifts in
Section~\ref{sec:field} give on this line at most a logarithmic
cost by the functional equation and absolute convergence at
$5/4$. The trivial zeros crossed have bounded multiplicity
and real part zero. At fixed derivative order the transform
on this strip is bounded by a fixed power of $L$ times
an arbitrarily prescribed inverse power of one plus the
absolute height, by choosing that order sufficiently high.
The zeros in each unit height interval at height $t_1$
number $O_F(\log(3q_1(2+|\xi|+|t_1|)))$.
First fix a decay order greater than four, then choose $D_3$
large enough that the sum beyond $L^{D_3}$ costs
$O(P_2 L^{-D_2})$ for the required $D_2$.
For the remaining zeros \eqref{eq:zerofree} gives a factor
$P_2^{-\delta_0/10}\le\exp(-c\ell^2/10)$ against the
trivial scale $P_2$. This absorbs any fixed power of $L$.
Restoring the omissions at the modulus and deleting higher
prime powers and primes of degree two costs
$O(P_2^{1/2}L^{C'})$. We obtain \eqref{eq:saved}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, bibliography, internal
reviews and finite diagnostic checks. These are proposed
proofs. No part is claimed to
have been verified and understood by a human. The results
of this paper have not been formally verified in Lean.

\end{document}